\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.2in,textheight=8.9in,
  hcentering,top=1.05in,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\AtBeginDocument{\let\setminus\smallsetminus}
\usepackage[hidelinks,linktoc=page]{hyperref}

\hypersetup{
  urlbordercolor={0 0 0},
  pdftitle={Constant-Loss Sender-Adaptive SIM-SO-CCA2 Encryption from Strictly Polynomial-Modulus Plain Decision-LWE},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Lattice-based cryptography, selective-opening security, SIM-SO-CCA2, plain decision-LWE, structural lower bounds}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Rring}{\mathcal{R}}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\enc}{\operatorname{encode}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PASS}{\mathsf{PASS}}
\newcommand{\FAIL}{\mathsf{FAIL}}

\title{\vspace{-1.8em}\large\bfseries Constant-Loss Sender-Adaptive SIM-SO-CCA2 Encryption\\[3pt]
from Strictly Polynomial-Modulus Plain Decision-LWE}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\kern.25pt\texttt{qianpeng@student.unimelb.edu.au}\kern.25pt}} \and Peiwei Wu}
\date{2027-01-03}

\makeatletter
\AddToHook{env/enumerate/before}{\if@inlabel\leavevmode\fi}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
To open ciphertexts issued before the simulator knows their messages, Libert et al.\ use all-but-many lossy trapdoor functions; in their Banerjee--Peikert example the pseudorandom function requires a slightly superpolynomial modulus-to-noise ratio. We obtain sender-adaptive SIM-SO-CCA2 from strictly polynomial-modulus plain Decision-LWE: for power-of-two width $1\le c\le n$, the one-run advantage coefficient is at most $c+6$ and the leading ciphertext expansion is $3105+3104n/c$.

A single column ($c=1$) gives coefficient $7$; at full width ($c=n$, slope $6209$) the one-run coefficient rises to $n+6$, but one longer input and up to $2(n+6)^2+1$ independent runs bring it down to $3$. These coefficients are independent of the number of challenges and openings. They measure advantage loss, not running time. The additive header cost remains large. A packing bound explains the order of the slope for a restricted class of encoders.

Our stateless public-key scheme is perfectly correct for arbitrary polynomial message lengths. We work in the standard model with a single secret per Decision-LWE input and a strictly polynomial modulus-to-noise ratio. The adversary can interleave decryption queries with requests for messages and complete sender tapes from one jointly sampled batch. An opening reveals how to authenticate a different ciphertext under the same header. The simulator checks such queries against the disclosed witness. A second inversion rule for fresh headers lets us switch the shared matrix while retaining the actual payload coins. Only then do we use conditional sampling to explain those coins.
\end{abstract}

\begingroup
\small
\vspace{-0.6em}
\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.28em \@plus\p@}%
    \setlength\@tempdima{1.6em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Opening a challenge never makes that ciphertext eligible for decryption. It can, however, make it easy to produce a different valid ciphertext with exactly the same header. The sender's tape reveals the authentication key, so the adversary can change the masked payload and compute a new tag. A simulator that rejected every query with that header would now give the wrong answer. Huang, Liu, and Qin~\cite{HLQ12} point out this difficulty for sender equivocation. In our proof the opening marks precisely when the simulator must stop rejecting such queries by default.

In sender-adaptive SIM-SO-CCA2 the adversary sees the public key, has decryption access and then specifies an efficient joint message sampler. It receives one batch of ciphertexts and can interleave further decryption queries with requests for individual messages and their full encryption tapes. The simulator learns only the lengths at issuance and each message at its first opening. The receiver's secret key stays private.

The reduction faces a different difficulty: it must decrypt fresh queries while embedding a sample whose secret it does not know. Our first ciphertext component uses $L=[U\mid V]$ and the second a matrix $Z_H$ computed publicly from the header $H$ and the same key. A private representation of $Z_H$ lets us discard the inversion trapdoor $R_0$ before switching the $c$ columns of $V$. At this point we still have the messages and actual payload coins, though the header coins already follow the programmed rule. Only in a fresh experiment at the endpoint do we know the factorization $V=US+F$ needed to change the openings.

\subsection{Main results and efficiency distinctions}\label{sec:results}

Let $n$ be the least power of two at least $\max(2^{16}, \lambda)$ for security parameter $\lambda \ge 1$, and set the strictly polynomial modulus $q = n^{256}$ with discrete Gaussian error width $n$ (modulus-to-noise ratio $n^{255}$). Our family is parameterized by any efficiently specified power of two $1 \le c \le n$.

\begin{table}[ht]
\centering
\caption{Advantage bounds and resource costs. The slope excludes additive overhead. One run uses $l_*$ input rows after padding; the repeated test uses $(2(n+6)^2+1)l_*$ rows (Section~\ref{sec:accounting}).}\label{tab:summary}
\vspace{4pt}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Variant & Adv.\ loss & Executions & Leading ciphertext slope \\
\midrule
Single-column switch ($c = 1$) & $7$ & $1$ & $3105 + 3104n$ \\

Constant leading slope ($c = n$, single run) & $n + 6$ & $1$ & $6209$ \\
Constant leading slope ($c = n$, repeated) & $3$ & $2(n+6)^2 + 1$ & $6209$ \\
\bottomrule
\end{tabular}
\end{table}

Theorem~\ref{thm:main-single} (Sections~\ref{sec:tools}\kern.12em--\kern.12em\ref{sec:proof}) bounds the distinguishing gap by $(c+6)\epsilon+1024Q^4 2^{-n}$ with at most one run of the environment. More challenges can increase the sample budget and the additive error. The coefficient of the Decision-LWE advantage, however, counts columns rather than ciphertexts: for $c=1$ it is $7$, while at $c=n$ it is $n+6$. The choice $c=2^{\lfloor(\log_2 n)/2\rfloor}$ makes both loss and slope $O(\sqrt n)$.

The last two rows describe the same encryption algorithm. Theorem~\ref{thm:repeated} (Section~\ref{sec:repeated}) combines the row splitting and independent additive offsets of Han, Yi, Liu, and Gu~\cite[proof of Theorem~13, Eq.~(27), pp.~81--82]{HYLG25} with a balanced reference and a majority test. The reference lets us take a majority without first estimating how often the base test accepts on a uniform input. Two fixed reductions, one per sign, suffice. Varying $1\le h_*\le c+6$ also permits coefficient $O(\sqrt n)$ with $O(n)$ executions at $c=n$. Even in the repeated test the additive error depends on the cost of a single execution, not on the number of trials.

\paragraph{Companion results.}
Sections~\ref{sec:rerand-extension}\kern.12em--\kern.12em\ref{sec:packing} are independent of the CCA2 proof.
\begin{itemize}
\item Propositions~\ref{prop:binary-lhl}\kern.12em--\kern.12em\ref{prop:support-criterion} analyze binary rerandomization and give an exact integer-box test for two messages to share a ciphertext.
\item Theorem~\ref{thm:row-extension} extends a sheared kernel basis by an independent uniform row with $O(256ql)$ table updates and failure probability at most $256\cdot 2^{-2n}$. Proposition~\ref{prop:direct-cpa} gives a separate direct CPA construction.
\item Theorem~\ref{thm:packing} bounds the group size for response-based encoders with a common nuisance subgroup (notation as in Section~\ref{sec:packing}). With $r=\lfloor n/c\rfloor$ and $d_*=\min\{1,\eta+\gamma,\eta/(1-\gamma)\}$,
\[
  \log_2|\mathcal{G}|\ge (r+1)\max\{0,1-\delta_I-2r d_*\}\log_2 D.
\]
This gives order $\Omega(1+n/c)$ for the expansion when separation succeeds with probability bounded below by a positive constant and $r d_*=o(1)$. Our first component has $\eta=0$ even at $c=n$, where the conditional bound matters. Propositions~\ref{prop:short-header} and~\ref{prop:binary-trials} bound short-header openings and amplification from independent binary outputs, respectively.
\end{itemize}

\paragraph{Expansion and running time.}
Two costs in Table~\ref{tab:summary} need qualification.
\begin{enumerate}
\item The slope measures amortized bits per message bit as the length grows. At $n=2^{16}$, the header core alone costs $v(n+1)k\approx3.1154\times10^{34}$ bits. The public key is independent of message length but also large.
\item The coefficients in Theorems~\ref{thm:main-single} and~\ref{thm:repeated} measure advantage, not time. Even one execution adds polynomial work for sampling, rational arithmetic and program evaluation. The repeated test allows $8{,}591{,}507{,}529$ executions at $c=n=2^{16}$.
\end{enumerate}
Pan, Wagner, and Zeng~\cite[Fig.~4, Def.~2.15]{PWZ23} study the sender game in which these costs arise. Their standard-model question~\cite[p.~6]{PWZ23} asks for compactness together with tightness, including comparable running time~\cite[p.~3]{PWZ23}. Neither row with constant slope supplies both.

\subsection{Technical overview: the shared-base change of variables}\label{sec:overview}

Write $y=Lx+e_0$ and $y'=Z_Hx+e_1$ for a block. The ordinary key has $L=\binom{A}{R_0 A+G}$. In the proof, programmed matrices $B_i=R_iL+\sigma_i^{\mathrm{bit}}G$ let a private evaluator express the public result as $Z_H=R_HL+p_HG$. Here $p_H$ is a predicate of the header and the secret certificate key $\sigma$.
\paragraph{Which witness answers a query?}
After rejecting malformed inputs and exact challenge strings, the oracle compares the entire header with each issued header. The table records when each rule enters the proof. Ordinary decryption needs none of these case distinctions.
\begin{center}\small
\begin{tabular}{@{}llp{.55\linewidth}@{}}
\toprule
Header & From & Oracle action \\
\midrule
Fresh, $p_H=1$ & Game 5 & Invert with $R_H$ and check both residuals and the tag. \\
Fresh, $p_H=0$ & Game 3 & Reject. \\
Copied, unopened & Game 8 & Reject only after Game 7; until then use the stored witness. \\
Copied, opened & Game 1 & Check using the cached witness, even after disclosure of the authentication key. \\
\bottomrule
\end{tabular}
\end{center}
For a fresh header with $p_H=1$, the difference $y'-R_Hy=Gx+e_1-R_He_0$ allows inversion for arbitrary $L$. Once all four cases can be handled without $R_0$ (using stored witnesses for both copied cases in Game~5), the proof erases it. On every programmed challenge header, $p_H=0$ and the gadget term vanishes.

\paragraph{Opening a fixed ciphertext.}
With decryption independent of the old trapdoor, Game~6 can switch the suffix of uniform $L$ one column at a time. For $c=1$ this is
\[
  L = [U \mid b] \;\longrightarrow\; [U \mid U s + F],
\]
where $F$ is one short error column. At the independently generated endpoint $L=[U\mid US+F]$, take $x=(r,z)^T$ with $r$ uniform on $\Rring^n$ and $z$ a short integer vector. On an issued header, $y=Uu+f_0$ and $y'=R_HUu+f_1$ modulo $q$, where
\[
  u = r + Sz \bmod q, \qquad
  \binom{f_0}{f_1} = \binom{F}{R_H F} z + \binom{e_0}{e_1}
  \quad \text{(retained over the integers)}.
\]
For each candidate $z$ there is exactly one $r=u-Sz\bmod q$, always with mass $q^{-n}$. Keeping $f$ over the integers fixes the errors as $f-Bz$, where $B=\binom{F}{R_HF}$. Thus the unbounded conditional weight is exactly proportional to $\exp(-\|z\|^2/X^2-\|f-Bz\|^2/W^2)$. There is no circular conditioning: $(u,f_0)$ for all blocks fix $Y$, and $Y$ and the issuer coins fix $H$ and then $R_H$ under the fixed key. The residue $z\bmod\beta$ supplies the mask. Section~\ref{sec:endpoint} separates three facts: near-uniform residue mass without a $\beta^c$ loss, approximate finite sampling on a specified translate, and exact re-encryption for every target.

\subsection{Related work and exact scope of novelty}\label{sec:related}

An efficient opening in a simulation proof has to produce coins the adversary can inspect. This requirement separates several otherwise close comparisons. Page and theorem numbers refer to the cited ePrint reports.

\paragraph{Tight and compact SIM-SO-CCA.}
Pan, Wagner, and Zeng~\cite{PWZ23} give compact, tight constructions in the random oracle model. They also derive a tight lattice instantiation from Regev encryption~\cite[pp.~3--7]{PWZ23}. Their game~\cite[Fig.~4, Def.~2.15]{PWZ23} allows repeated adaptive opening queries and excludes all issued ciphertexts from decryption. We replace the separate message draws by one joint draw. Lyu, Liu, Han, and Gu~\cite{LLHG18} give standard-model matrix-DDH constructions with one opening set. Their tightness convention allows dependence on the security parameter, but not on the query counts~\cite[pp.~2--3, footnote~6]{LLHG18}. Pan and Zeng~\cite[Thm.~4.2]{PZ23} analyze adaptive SO-CCA in the quantum random oracle model.

\paragraph{Lattice SIM-SO-CCA and sender-equivocable encryption.}
Libert, Sakzad, Stehl\'e, and Steinfeld~\cite{LSSS17} use all-but-many lossy trapdoor functions and weak efficient opening for SIM-SO-CCA2~\cite[\S4.3]{LSSS17}. Their Banerjee--Peikert PRF example permits a polynomial ciphertext modulus but uses a slightly superpolynomial modulus-to-noise ratio for the PRF. Kitagawa, Matsuda, and Tanaka~\cite{KMT19} obtain SO-CCA via a tailored KEM. Their adversary chooses one opening set and retains decryption access afterwards~\cite[\S7.2, Fig.~6, Thm.~11]{KMT19}. Xagawa~\cite{Xag21} derives standard-model SIM-SSO-CCA from lattices or codes via obliviously samplable PKE and tailored KEMs~\cite[pp.~4, 14]{Xag21}. We do not claim the first such lattice scheme. Huang, Liu, and Qin~\cite[pp.~7--8]{HLQ12} explain why a new tag on otherwise copied data can matter after disclosure.

\paragraph{Compact IND-SO-CCA and non-committing encryption.}
Hofheinz, Host\'akov\'a, Kastner, Klein, and \"Unal~\cite[Thm.~3, p.~27]{HHKKU23} obtain constant expansion for IND-SO-CCA; their proof uses an inefficient intermediate opener. Jin et al.~\cite[pp.~60--62]{JLWYG24} describe a polynomial-modulus (module-)LWE instantiation in the IND game with efficiently resamplable messages. Neither comparison supplies the efficient sender simulator required here. Brakerski et al.~\cite[pp.~2, 10--11]{BBDGM20} give constant-rate non-committing encryption; their LWE case uses a superpolynomial modulus-to-noise ratio and their game does not offer adaptive decryption. Lai et al.~\cite[Fig.~1]{LYHW21} allow both sender and receiver exposure. Brunetta, Heum, and Stam~\cite{BHS23} classify opening interfaces. Heum~\cite[Thms.~1--2]{Heu25} shows that implications between restricted simulation and indistinguishability games under CCA depend on the sampler. We prove security directly in our stated game.

\paragraph{Tight multi-instance reductions from LWE.}
Han, Liu, Wang, and Gu~\cite[\S5]{HLWG23} analyze almost-tight reductions for several secrets on a common design. Bellare et al.~\cite[Thms.~C.1--C.2]{BRTZ24} obtain corruption-dependent factors for random-oracle encryption. Our repeated test instead needs independent designs. We use the first step of Han, Yi, Liu, and Gu~\cite[proof of Thm.~13, Eq.~(27), pp.~81--82]{HYLG25}, not their subsequent sample conversion. Section~\ref{sec:repeated} proves the splitting identity from~\cite{HYLG25} directly and analyzes the separate balanced-reference test. Theorem~\ref{thm:main-single} needs neither step.

\paragraph{Scope of novelty.}
We combine plain polynomial-modulus Decision-LWE, perfect correctness, adaptive full-tape openings and CCA2 decryption with a one-run coefficient of $7$ at $c=1$. Repetition changes the resource budget. The packing bound concerns only the stated encoder class.

\section{Assumption, Security Model, and Matrix Tools}\label{sec:tools}

\subsection{Parameters, plain Decision-LWE, and sender-adaptive SIM-SO-CCA2}\label{sec:model}

The algorithms and oracle queries are classical. For security parameter $\lambda \ge 1$, let $n$ be the least power of two satisfying $n \ge \max(2^{16}, \lambda)$, and define
\[
  q = n^{256}, \quad
  k = \log_2 q = 256 \log_2 n, \quad
  a = nk, \quad
  p = 64 \log_2 n, \quad
  \beta = 2^p = n^{64}, \quad
  \Rring = \Z/q\Z.
\]
For $s > 0$, denote by $D_s$ the discrete Gaussian distribution on $\Z$ with probability mass proportional to $\exp(-j^2 / s^2)$ (corresponding to parameter $\sqrt{\pi} s$ under the $\exp(-\pi j^2/s^2)$ convention). All draws from $\Rring$ or matrices over $\Rring$ without an explicit distribution are independent and uniform.

\paragraph{Plain single-secret Decision-LWE assumption.}
For every polynomial sample count $l = l(\lambda)$, we assume that every uniform probabilistic polynomial-time (PPT) distinguisher $\mathcal{B}$ has negligible distinguishing advantage
\[
  \Adv_{\mathrm{LWE}}(\mathcal{B})
  = \bigl|\Pr[\mathcal{B}(U, Us + e) = 1] - \Pr[\mathcal{B}(U, u) = 1]\bigr|,
\]
where $U \gets \Rring^{l \times n}$, $s \gets \Rring^n$, $e_i \gets D_n$ independently for $1 \le i \le l$, and $u \gets \Rring^l$. Each challenge instance contains a single secret $s$, strictly polynomial modulus $q = n^{256}$, and strictly polynomial modulus-to-noise ratio $q/n = n^{255}$. No structured matrix assumption, auxiliary PRF/PRG, public setup, or random oracle is assumed. The entire proof applies identically to nonuniform polynomial-size environments under the corresponding nonuniform assumption.

\paragraph{Sender-adaptive SIM-SO-CCA2 experiment.}
Fix any efficiently specified power of two $1 \le c \le n$ (including $c = 1$ and $c = n$). A public-key encryption scheme achieves sender-adaptive SIM-SO-CCA2 security if for every PPT adversary $\mathcal{A}$ there exists a PPT simulator $\mathcal{S}$---independent of the final distinguishing relation $\mathcal{D}$---such that for every PPT test $\mathcal{D}$, every polynomial challenge count, and all polynomial message lengths, the real and ideal outputs are computationally indistinguishable:
\begin{itemize}
\item \emph{Real experiment ($\mathrm{Real}$).} The adversary receives a fresh public key $\mathrm{pk}$ and adaptive access to the decryption oracle. It outputs an efficiently computable joint message sampler $\mathcal{M}$ (with bounded output lengths) and retains state. The experiment privately samples a message vector $\mathbf{m} = (m_1, \dots, m_\nu)$ from $\mathcal{M}$ using fresh private sampler coins, encrypts each $m_i$ independently with fresh fair encryption tapes $\omega_i$ to form challenge ciphertexts $\mathrm{ct}_1, \dots, \mathrm{ct}_\nu$, and returns $(\mathrm{ct}_1, \dots, \mathrm{ct}_\nu)$ to $\mathcal{A}$. Thereafter, $\mathcal{A}$ may adaptively interleave decryption queries and opening queries. Decryption rejects any query whose bit string equals an issued challenge ciphertext $\mathrm{ct}_i$ (including after index $i$ has been opened). An opening query on index $i$ returns $(m_i, \omega_i)$, with identical cached answers on repeated queries to the same $i$. Finally $\mathcal{A}$ outputs a string $\mathrm{out}$, and $\mathcal{D}$ receives $(\mathcal{M}, \mathbf{m}, \mathcal{I}, \mathrm{out})$, where $\mathcal{I}$ is the opened index set.
\item \emph{Ideal experiment ($\mathrm{Ideal}$).} The simulator $\mathcal{S}$ outputs a sampler $\mathcal{M}$, learns only the message lengths $(\ell_1, \dots, \ell_\nu)$ of $\mathbf{m} \gets \mathcal{M}$, and obtains $m_i$ only by issuing an opening request that records $i$ in $\mathcal{I}$. Finally $\mathcal{S}$ outputs $\mathrm{out}$, and $\mathcal{D}$ receives $(\mathcal{M}, \mathbf{m}, \mathcal{I}, \mathrm{out})$.
\end{itemize}
There is one challenge batch. The sampler may correlate its outputs arbitrarily, but its coins are private and independent of the encryption tapes. For each fixed environment a single polynomial must bound the composite experiment, including description, execution and output of every sampler it can select on any transcript. Separate polynomial bounds of unbounded degree for different sampler descriptions would not suffice. Receiver exposure is excluded.

\paragraph{Cost envelope and main single-execution theorem.}
For a fixed environment $(\mathcal{A}, \mathcal{D})$, a single polynomial $Q \ge n^{12}$ bounds the following sum in any one execution of a real, ideal or reduction algorithm: input and transcript bits, oracle queries, ciphertext blocks, generated tree entries, sample rows, random scalar draws, issued headers, matrix entries, sampler coordinates and statistical replacements. Equivalently, $Q$ may bound the total bit operations of the bounded implementations, counting the coordinates of any conceptual exact draw in place of its bounded implementation. We use $Q$ only in the analysis. Key generation is independent of it, and the reductions allocate rows from the matrix dimensions and a bound on the number of issued headers.

\begin{theorem}[Single-execution constant-loss SIM-SO-CCA2]\label{thm:main-single}
For every power of two $1 \le c \le n$, the stateless public-key encryption scheme of Section~\ref{sec:scheme} is perfectly correct for all honestly generated tapes and all message lengths $\ell \ge 0$, has leading ciphertext expansion coefficient $1 + 3104(1 + n/c)$, and satisfies sender-adaptive SIM-SO-CCA2 security: for every PPT adversary $\mathcal{A}$ there is a PPT simulator $\mathcal{S}$ independent of $\mathcal{D}$ such that for every PPT distinguisher $\mathcal{D}$ with cost envelope $Q \ge n^{12}$,
\begin{equation}\label{eq:main-bound}
  \bigl|\Pr[\mathrm{Real} = 1] - \Pr[\mathrm{Ideal} = 1]\bigr|
  \;\le\; (c + 6)\epsilon + 1024\, Q^4 2^{-n},
\end{equation}
where $\epsilon = \max_{1 \le i \le 5} \Adv_{\mathrm{LWE}}(\mathcal{B}_i)$ is the maximum distinguishing advantage among the five explicit uniform single-input reductions in Section~\ref{sec:accounting} (or, alternatively, the maximum of the two fixed uniform signed mixtures $\mathcal{B}_+, \mathcal{B}_-$), each running the environment at most once with additive polynomial overhead. In particular, setting $c = 1$ gives advantage coefficient $7$ with leading ciphertext expansion coefficient $3105 + 3104n$, while $c = n$ gives advantage coefficient $n + 6$ with leading ciphertext expansion coefficient $6209$.
\end{theorem}

\subsection{Matrix conventions and short products}\label{sec:short-products}

Vectors are column vectors. A two-row binomial layout $\binom{X}{Y}$ or vertical stack denotes vertical concatenation of matrices or vectors; horizontal concatenation is written $[X \mid Y]$. Ring elements in $\Rring$ are serialized as the $k$ bits of their least nonnegative representatives in $\{0, \dots, q-1\}$, least significant bit first, and centered into $[-q/2, q/2)$. Matrices are serialized in row-major order. Write $\bits(\cdot)$ for conversion of a ring vector to bits and $\res(\cdot)$ for the inverse map. Define the dimension parameters
\[
  w = 256, \quad h(t) = 264t, \quad g(t) = 256t, \quad f(t) = 520t,
\]
\[
  d = n + c, \quad h = h(d), \quad g = g(d), \quad m = f(d) = h + g, \quad M = m + g = 776d.
\]
Observe that $k = 256 \log_2 n \le n$ for all $n \ge 2^{16}$ (it holds at $n = 2^{16}$ since $256 \cdot 16 = 4096 < 65{,}536$, and doubling $n$ adds only $256$ to $k$). Consequently, $a = nk \le n^2$, $d \le 2n$, and $M = 776d < n^2$.

For any integer $t \ge 1$, let $G_t \in \Rring^{g(t) \times t}$ be the block-diagonal gadget matrix whose $i$-th block is the column $(1, n, n^2, \dots, n^{w-1})^T$ and zero elsewhere, and write $G = G_d$. Expanding each ring coordinate into base-$n$ unsigned digits in $\{0, \dots, n-1\}$ in increasing order defines $D(y)$ with $D(y) G_t = y$ for every row vector $y \in \Rring^{1 \times t}$; apply $D(\cdot)$ row-wise to matrices.

We measure statistical closeness by total variation distance $\Delta(P, Q) = \frac{1}{2}\sum_x |P(x) - Q(x)|$. Coupling via $\min(P(x), Q(x))$ ensures that post-processing contracts $\Delta$ and sequential hybrids add, including conditional transitions bounded uniformly over earlier histories. Matrix norms $\|\cdot\|$ denote Euclidean operator norms unless subscripted (e.g., $\|\cdot\|_{\max}$ for maximum entry magnitude). By Cauchy--Schwarz, a $u \times v$ matrix $A$ satisfies $\|A\| \le \sqrt{uv}\,\|A\|_{\max}$.

\begin{lemma}[Short products over composite modulus $q = n^{256}$]\label{lem:short-products}
Let $A \gets \Rring^{t \times l}$ with $l \ge h(t) = 264t$, and let $r$ be uniform on the integer box $[0, n)^l$. Then $\Delta\bigl((A, Ar), (A, u)\bigr) \le 2^{-2t}$ for independent uniform $u \gets \Rring^t$. For $s$ independent short columns $R \gets [0, n)^{l \times s}$ given the same $A$, $\Delta\bigl((A, AR), (A, U)\bigr) \le s 2^{-2t}$; known additive offsets and negation preserve the bound.
\end{lemma}

\begin{proof}
For independent draws $r, r' \gets [0, n)^l$, put $2^j = \gcd(q, r_1 - r'_1, \dots, r_l - r'_l)$. A uniform row $a^T \in \Rring^{1 \times l}$ makes $a^T(r - r')$ uniform over the subgroup of multiples of $2^j$ in $\Rring$. Indeed, the term of least $2$-adic valuation in the difference already gives this law, and each remaining independent term translates it within the subgroup. When $r = r'$ the subgroup consists of $0$ alone ($2^j = q$). Averaging the conditional collision probability over $A$ gives $\E_A[\Pr_{r, r'}[Ar = Ar' \mid A]]$, which after multiplication by $q^t$ equals $\E[2^{jt}]$.

For each $1 \le i < \log_2 n$, divisibility of all $l$ differences $r_\nu - r'_\nu$ by $2^i$ has probability $2^{-il}$. Divisibility by $n$ forces $r = r'$ since $r_\nu, r'_\nu \in [0, n)$, which has probability $n^{-l}$. Thus the excess over $1$ satisfies
\[
  \E[2^{jt}] - 1
  \;\le\; \sum_{i=1}^{\log_2 n - 1} 2^{i(t - l)} + q^t n^{-l}
  \;\le\; 2^{1 - 263t} + n^{-8t}
  \;<\; 2^{-4t},
\]
using $l \ge 264t$, $q = n^{256}$, and $n \ge 2^{16}$. For any distribution $(p_x)$ on $N$ points, Cauchy--Schwarz gives $\Delta(p, \mathrm{Unif}) \le \frac{1}{2}\sqrt{N \sum_x p_x^2 - 1}$. Applying this conditionally on $A$ and applying Cauchy--Schwarz again to the outer expectation yields
\[
  \Delta\bigl((A, Ar), (A, u)\bigr)
  \;\le\; \tfrac{1}{2}\sqrt{\E[2^{jt}] - 1}
  \;<\; 2^{-2t}.
\]
For $s$ independent columns $R$, a column-by-column hybrid averaged over $A$ costs at most $s 2^{-2t}$.
\end{proof}

\subsection{Gadget inversion with canonical tie-breaking}\label{sec:inversion}

Sample $A \gets \Rring^{h \times d}$ and $R_0 \gets [0, n)^{g \times h}$, and set
\[
  L = \binom{A}{R_0 A + G} \in \Rring^{m \times d}.
\]
Applying Lemma~\ref{lem:short-products} to $A^T$ shows that the public marginal of $L$ is within total variation distance $g 2^{-2d}$ of uniform on $\Rring^{m \times d}$.

\begin{lemma}[Gadget inversion]\label{lem:inversion}
Let $V \in \Rring^{h' \times d}$ be arbitrary (possibly rank-deficient), $R \in \Z^{g \times h'}$, and consider any pair of vectors $y \in \Rring^{h'}$, $y' \in \Rring^g$ satisfying
\[
  y = Vx + e, \qquad y' = (RV + G)x + e' \pmod{q}
\]
for some $x \in \Rring^d$ and integer errors $e, e'$ with $\|e' - Re\|_{\max} < q/(2n)$. Then the deterministic radix-decoding algorithm below uniquely recovers $x$ from $(y, y', R)$.
\end{lemma}

\begin{proof}
The contribution of the arbitrary matrix cancels in $w^* = y' - Ry = Gx + (e' - Re) \pmod{q}$. On each length-$w$ gadget block corresponding to a coordinate $x_\nu$ of $x$, the $w$-th entry (at power $n^{w-1} = q/n$) carries $x_\nu \cdot (q/n)$ modulo $q$, perturbed by a residual strictly smaller in magnitude than $q/(2n)$. Rounding this entry to the nearest multiple of $q/n$ on the circle $\Z/q\Z$ uniquely recovers the least significant base-$n$ digit $x_{\nu,0} \in \{0, \dots, n-1\}$. Inductively, after recovering the lower digits $x_{\nu,0}, \dots, x_{\nu,j-1}$ and forming the partial sum $\tilde{x}_j = \sum_{r=0}^{j-1} x_{\nu,r} n^r$, subtracting $n^{w-1-j} \tilde{x}_j \pmod{q}$ from the $(w-j)$-th block entry leaves $x_{\nu,j} \cdot (q/n)$ modulo $q$ plus the same strictly bounded residual, uniquely recovering $x_{\nu,j}$. After $w$ steps all of $x \in \Rring^d$ is recovered.

To specify the algorithm completely on arbitrary (possibly invalid) inputs, we fix the canonical midpoint tie-breaking rule: when rounding a residue $t \in \{0, \dots, q-1\}$ to a multiple of $\mathrm{step} = q/n$ on the circle $\Z/q\Z$, choose the digit $d' \in \{0, \dots, n-1\}$ minimizing the circular distance $\min\bigl((t - d'\,\mathrm{step}) \bmod q,\; (d'\,\mathrm{step} - t) \bmod q\bigr)$, breaking any tie toward the \emph{smaller least nonnegative representative} in $\{0, \dots, q-1\}$ (equivalently, the smaller digit $d'$). Explicitly,
\[
  d' = \begin{cases}
    0 & \text{if } 2t \ge 2q - \mathrm{step}, \\
    \bigl\lfloor (2t + \mathrm{step} - 1)/(2\,\mathrm{step}) \bigr\rfloor & \text{otherwise.}
  \end{cases}
\]
On valid inputs satisfying $\|e' - Re\|_{\max} < q/(2n)$ no tie occurs, $x$ is uniquely determined, and any centered error vectors of magnitude strictly below $q/2$ are likewise uniquely determined by $y - Vx$ and $y' - (RV + G)x$.
\end{proof}

\subsection{A salt matrix with a short kernel basis}\label{sec:salt-basis}

\begin{lemma}[Short kernel basis]\label{lem:salt-basis}
For $t \in \{n, n+1\}$, draw $A \gets \Rring^{t \times h(t)}$ and $R \gets [0, n)^{h(t) \times g(t)}$, and form
\[
  D_0 = [A \mid G_t^T - AR] \in \Rring^{t \times f(t)}.
\]
Then $\Delta(D_0, \mathrm{Unif}) \le g(t) 2^{-2t}$, and from $(A, R)$ one can deterministically construct in polynomial time both an integer preimage map $u \mapsto x_u$ satisfying $D_0 x_u = u \pmod{q}$ for every $u \in \Rring^t$ and an ordered integral basis $B$ of the full integer kernel $\Lambda_q^\perp(D_0) = \{x \in \Z^{f(t)} : D_0 x = 0 \pmod{q}\}$ such that every basis vector satisfies $\|b_i\| < n^6$ and every Gram--Schmidt orthogonalization vector satisfies $\|b_i^*\| \ge 1/(1 + n f(t))$.
\end{lemma}

\begin{proof}
The total variation bound follows from Lemma~\ref{lem:short-products}. Define the unimodular integer shear $\Psi(z, y) = (z + Ry, y)$, whose inverse is $\Psi^{-1}(z', y) = (z' - Ry, y)$. Because $D_0 \Psi(z, y) = Az + G_t^T y \pmod{q}$, $\Psi$ maps solutions for $[A \mid G_t^T]$ bijectively onto solutions for $D_0$. For any syndrome $u \in \Rring^t$, setting $x_u = \Psi(0, D(u^T)^T)$ satisfies $D_0 x_u = G_t^T D(u^T)^T = u \pmod{q}$.

Before shearing, define the ordered list of $f(t)$ integer kernel vectors of $[A \mid G_t^T]$:
\begin{enumerate}
\item For each of the $t$ gadget blocks (with zero leading part in $\Z^{h(t)}$), take the $w$ relations $n e_j - e_{j+1}$ for $0 \le j < w - 1$, followed by $n e_{w-1}$.
\item For each leading coordinate $1 \le i \le h(t)$, take $(e_i, D((-Ae_i)^T)^T)$.
\end{enumerate}
To verify that these generate the full kernel of $[A \mid G_t^T]$, take any $(z, y)$ with $Az + G_t^T y = 0 \pmod{q}$. Subtracting integer combinations of the second group clears $z$ to $0$, leaving $G_t^T y' = 0 \pmod{q}$. In each gadget block, reducing modulo $n$ shows the first entry of $y'$ is divisible by $n$; clearing it with $n e_0 - e_1$ and dividing the congruence by $n$ inductively clears all $w$ entries down to $n e_{w-1}$. Lower/upper block triangularity proves linear independence over $\Z$, so the sheared vectors $b_i = \Psi(\tilde{b}_i)$ form an integral basis of $\Lambda_q^\perp(D_0)$.

Since $f(t) < n^2$, each sheared basis vector has entry magnitude at most $n + f(t) n^2 + 1$ and hence Euclidean norm $\|b_i\| \le \sqrt{f(t)}(n + f(t)n^2 + 1) < n^6$. Before shearing, the distance of each $\tilde{b}_i$ to the span of earlier vectors is at least $1$: within each gadget block, $\|(nI - \mathrm{shift})v\| \ge (n - 1)\|v\|$ by the reverse triangle inequality, and each leading-unit vector introduces an unused unit coordinate. Because $\|\Psi^{-1}\| \le 1 + \|R\| \le 1 + n f(t)$, shearing reduces Euclidean distances to prior spans by at most a factor $1 + n f(t)$, giving $\|b_i^*\| \ge 1/(1 + n f(t))$.
\end{proof}

\section{Finite-Tape Discrete Gaussian Sampling and Complete Coin Opening}\label{sec:sampling}

An opening discloses the fair bits behind each sample. We therefore need to sample a coordinate and, in the reverse direction, to recover an honest tape for a prescribed value. The widths and error budgets are
\[
  X = n^{80}, \qquad W = n^{128}, \qquad P = n^2, \qquad \delta = 2^{-n}, \qquad \delta_0 = 2^{-2n}.
\]
Honest salts and short payload coordinates use width $X$, and ciphertext errors use width $W$. An \emph{honest} coordinate of width $s$ uses cutoff $n^6 s$; fresh simulated dummy coordinates, issuer errors, and auxiliary reduction errors use cutoff $ns$ at their respective widths. Unbounded Gaussians appear only in the Decision-LWE assumption and in probability calculations; every executed algorithm uses finite fair-coin tapes.

\subsection{One-dimensional sampling and honest interval disclosure}\label{sec:1d-sampling}

Let $Z_s(b) = \sum_{j \in \Z} \exp(-(j - b)^2 / s^2)$ and $I = \int_{\R} e^{-x^2}\,dx = \sqrt{\pi}$.

\begin{lemma}[One-dimensional finite sampling and tape opening]\label{lem:1d-sampling}
For every $s \ge n$ and every real center $b$,
\begin{equation}\label{eq:theta-tail}
  Z_s(b) = s I (1 + \theta), \quad |\theta| \le 4 e^{-s^2},
  \qquad\text{and}\qquad
  \Pr_{j \gets D_{s,b}}\bigl[|j - b| > ns\bigr] \le 3 e^{-n^2/2},
\end{equation}
where $D_{s,b}$ puts mass proportional to $\exp(-(j-b)^2/s^2)$ on $j \in \Z$. Moreover, for any rational center $b$ and rational $s^{-2} \le n^{-2}$ with cutoff $C \in \{ns, n^6 s\}$ retaining at most $N_* = 3 n^{134} + 3$ integers and maximum exponent $v = (j-b)^2/s^2 \le n^{12}$:
\begin{enumerate}
\item There is a deterministic polynomial-time finite-tape sampler consuming a uniform $P$-bit integer tape that outputs every retained integer with positive probability (at least one tape per retained integer) and has total variation distance at most $3 e^{-n^2/2} + 7 N_* 2^{-P} < \delta_0$ from the unbounded distribution $D_{s,b}$.
\item Given any value $j$ in the honest cutoff range, reconstructing its honest interval $[L_j, L_j + b_* - 1]$ of size $b_* \ge 1$ and outputting $L_j + (U \bmod b_*)$ for $U \gets \{0, \dots, 2^{P+n^2} - 1\}$ yields a tape within total variation distance $2^{-n^2}$ of uniform on the honest tapes producing $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
The $1$-periodic function $b \mapsto Z_s(b)$ converges uniformly by Gaussian decay. Its $l$-th Fourier coefficient is
\[
  \int_0^1 Z_s(b) e^{-2\pi i l b}\,db
  = \int_{\R} e^{-x^2/s^2} e^{-2\pi i l x}\,dx
  = s I e^{-\pi^2 l^2 s^2},
\]
where the identity $J(t) = \int_{\R} e^{-x^2 - itx}\,dx = I e^{-t^2/4}$ follows by differentiating under the integral sign and integrating by parts to obtain $J'(t) = -\frac{t}{2}J(t)$ with $J(0) = I$. The Fourier series converges absolutely, and the continuous difference $g(b) = Z_s(b) - \sum_{l \in \Z} s I e^{-\pi^2 l^2 s^2} e^{2\pi i l b}$ has all Fourier coefficients equal to zero. Convolving $g$ with the Fej\'er kernel $K_N(x) = N^{-1}\bigl|\sum_{j=0}^{N-1} e^{2\pi i j x}\bigr|^2$ gives $0$ identically; since $\int_0^1 K_N = 1$ and $K_N(x) \le 1/(N \sin^2(\pi\eta))$ for distance at least $\eta \in (0, 1/2)$ from $\Z$, uniform continuity of $g$ implies $g * K_N \to g$ uniformly, hence $g \equiv 0$. Bounding the two tails $l \ne 0$ by a geometric series gives $|\theta| \le 2 \sum_{l \ge 1} e^{-\pi^2 l^2 s^2} \le 4 e^{-s^2}$. For the tail probability, factoring out $e^{-n^2/2}$ gives
\[
  \sum_{|j - b| > ns} e^{-(j - b)^2 / s^2}
  \;\le\; e^{-n^2/2} \sum_{j \in \Z} e^{-(j - b)^2 / (2s^2)}
  = e^{-n^2/2} Z_{\sqrt{2} s}(b),
\]
and $Z_{\sqrt{2} s}(b) / Z_s(b) \le \sqrt{2}(1 + 4e^{-2n^2})/(1 - 4e^{-n^2}) \le 3$.

For the finite algorithm, enumerate all $N \le N_*$ integers $j$ satisfying $(j - b)^2 / s^2 \le C^2 / s^2$ via exact rational arithmetic. For each exponent $v = (j-b)^2/s^2 \le n^{12}$, evaluate the Taylor polynomial of $e^{-v}$ at $0$ through degree $u - 1$, where $u$ is the least even integer satisfying $u \ge 16(v + P + 1)^2$, and clamp to $[0, 1]$. Repeated integration of the remainder bounds the truncation error by $v^u / u! \le 2^{-u}$ since $u! \ge (u/2)^{u/2}$. At least one retained integer satisfies $|j - b| \le 1/2$, hence true weight at least $e^{-1/(4n^2)} \ge 1/2$. Normalizing the clamped approximations therefore alters total $\ell_1$ mass by at most $4 N_* 2^{-P}$ (hence variation distance by at most $2 N_* 2^{-P}$; we absorb the factor $4$ conservatively).

Order the $N$ retained points increasingly with approximate normalized weights $p_i$. Assign point $i$ a consecutive block of $1 + \lfloor (2^P - N) p_i \rfloor$ tapes out of $\{0, \dots, 2^P - 1\}$, adding $1$ to each of the earliest $2^P - \sum_i (1 + \lfloor (2^P - N) p_i \rfloor) < N$ blocks so total tape count equals $2^P$. Every retained point receives at least one tape, and summing absolute count deviations bounds the interval-rounding variation error by $3 N 2^{-P}$. Combining truncation, Taylor normalization, and rounding yields total variation error at most $3 e^{-n^2/2} + 7 N_* 2^{-P} < \delta_0$ (using $N_* < 2^{n^2/4}$, verified by $134\log_2 n + 3 < n^2/4$ for all $n \ge 2^{16}$). Because $N_*$ and $u$ are polynomial in $n$, direct enumeration and exact rational arithmetic run in polynomial time.

Finally, to open a value $j$ from its honest range, compute its honest interval $[L_j, L_j + b_* - 1]$ and draw $U \gets \{0, \dots, 2^{P+n^2} - 1\}$ to output $L_j + (U \bmod b_*)$. Each residue count differs from $2^{P+n^2}/b_*$ by at most $1$, so the total variation distance from uniform on the interval is at most $b_* / 2^{P + n^2} \le 2^{-n^2}$. Conditioned on all sampled values, honest tapes are independent uniforms on their respective intervals, and all derived scheme computations depend only on the values.
\end{proof}

\subsection{\texorpdfstring{T\kern.06em r}{Tr}anslates in a rational metric}\label{sec:lattice-sampling}

Let $B = (b_1, \dots, b_t) \in \Z^{t \times t}$ be an integral basis of a full-dimensional lattice, $J \in \mathbb{Q}^{t \times t}$ symmetric positive definite with $J \succeq I_t / X^2$, and $b \in \mathbb{Q}^t$. Write $\langle u, v \rangle_J = u^T J v$ and $\|v\|_J^2 = v^T J v$.

\begin{lemma}[Rational-metric lattice translate sampler]\label{lem:lattice-sampling}
Suppose $t < n^2$, $\|b_i\|_J \le 1/n$ for all $i$, and the $J$-Gram--Schmidt orthogonalization $(b_1^*, \dots, b_t^*)$ satisfies $\|b_i^*\|_J \ge 1/W$ for all $i$. For any integer translate $x_0 + B\Z^t$, consider the sequential sampler that sets $b' = b - x_0$, loops $i = t, t-1, \dots, 1$, samples $c_i \in \Z$ using Lemma~\ref{lem:1d-sampling} with center $\langle b', b_i^* \rangle_J / \|b_i^*\|_J^2$, width $1 / \|b_i^*\|_J$, and cutoff $n$ widths, updates $b' \gets b' - c_i b_i$, and outputs $x = x_0 + \sum_{i=1}^t c_i b_i$. Then:
\begin{enumerate}
\item Every translate $x_0 + B\Z^t$ has total Gaussian weight $\sum_{x \in x_0 + B\Z^t} \exp(-\|x - b\|_J^2)$ lying in the common interval
\[
  \Bigl(\prod_{i=1}^t \frac{I}{\|b_i^*\|_J}\Bigr) \bigl[(1 - 4e^{-n^2})^t,\; (1 + 4e^{-n^2})^t\bigr],
\]
whose endpoint ratio minus $1$ is at most $32 t e^{-n^2} < \delta_0$.
\item Consequently, the unbounded sequential sampler is within total variation distance $\delta_0$ of the exact discrete Gaussian on $x_0 + B\Z^t$ with density proportional to $\exp(-\|x - b\|_J^2)$, and the finite-tape implementation adds at most $t \delta_0$ (total at most $(t+1)\delta_0$) while deterministically guaranteeing $\|x - b\|_J \le n\sqrt{t}$.
\item On any finite partition of a lattice into disjoint translates of $B\Z^t$, the induced distribution over translate indices is within $\delta_0$ of uniform, regardless of the number of translates.
\item The exact rational Gram--Schmidt computations run in polynomial time in $n$ and the bit lengths of $(B, J, b, x_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since earlier basis vectors $b_1, \dots, b_{i-1}$ are $J$-orthogonal to $b_i^*$, decomposing $x - b$ along $(b_i^*)$ gives
\[
  \|x - b\|_J^2 = \sum_{i=1}^t \|b_i^*\|_J^2 \Bigl(c_i - \frac{\langle b^{(i)}, b_i^* \rangle_J}{\|b_i^*\|_J^2}\Bigr)^2,
\]
where $b^{(i)}$ is the residual center at step $i$. Because $\|b_i^*\|_J \le \|b_i\|_J \le 1/n$, every conditional width $s_i = 1 / \|b_i^*\|_J$ lies in $[n, W]$. Under unbounded one-dimensional draws, each lattice point $x \in x_0 + B\Z^t$ receives probability equal to $\exp(-\|x - b\|_J^2)$ divided by $\prod_{i=1}^t Z_{s_i}(\mu_i)$, which by~\eqref{eq:theta-tail} lies in $\bigl(\prod_i I / \|b_i^*\|_J\bigr)[(1 - 4e^{-n^2})^t, (1 + 4e^{-n^2})^t]$ uniformly across all paths. Summing over all $x \in x_0 + B\Z^t$ forces the total mass of \emph{every} translate to lie in the exact same interval.

Using $(1 + \eta)^t \le 1/(1 - t\eta)$ for $t\eta < 1$ and $(1 - \eta)^t \ge 1 - t\eta$ with $\eta = 4e^{-n^2}$, the ratio of upper to lower endpoints minus $1$ is at most $32 t e^{-n^2} < \delta_0$. Dividing point masses by their translate sum proves variation distance at most $\delta_0$ from the target Gaussian; dividing translate weights by their mean proves that the translate index distribution over any finite family of disjoint translates is within $\delta_0$ of uniform, with no factor depending on the number of translates. Replacing each of the $t$ one-dimensional draws by the finite sampler of Lemma~\ref{lem:1d-sampling} adds at most $t \delta_0$ and ensures every standardized coordinate deviation is at most $n$, so $\|x - b\|_J \le n\sqrt{t}$.

Finally, each Gram--Schmidt projection solves a prefix rational Gram linear system of dimension at most $t < n^2$. After clearing denominators, a $t \times t$ integer matrix with $b_0$-bit entries has determinant magnitude at most $t! 2^{t b_0}$, and by the block determinant formula every intermediate elimination entry is a ratio of minors, yielding polynomial bit length. The output bound $\|x - b\|_J \le n\sqrt{t}$ together with $J \succeq I_t / X^2$ bounds $\|x - b\|$ and hence the bit lengths of all coefficients $c_i$ polynomially.
\end{proof}

\paragraph{Application to the salt matrix.}
For the salt kernel basis $B$ of Lemma~\ref{lem:salt-basis} ($t = f(n)$), take $J = I_{f(n)} / X^2$ and center $b = 0$. The metric hypotheses follow from $n^6 / X < 1/n$ and $X(1 + n f(n)) < W$. Since $D_0$ is surjective onto $\Rring^n$, all syndromes have equal total Gaussian weight up to multiplicative error $1 \pm \delta_0$, and every sampled salt satisfies $\|\xi\| \le n\sqrt{f(n)} X < n^6 X$, hence lies strictly inside the honest salt range.

\section{Header Certificates}\label{sec:certificates}

How can the simulator recognize the headers it can decrypt? It issues headers with a private certificate ($p_H=0$). In the proof, switching the core costs computational advantage; the public matrix, salt and tape distributions contribute statistical errors. A fresh header with $p_H=1$ permits inversion without the trapdoor for $L$. Ordinary key generation and encryption never use certificates.

\subsection{One checked-relation bound}\label{sec:relation}

\begin{lemma}[Checked-relation bound]\label{lem:relation}
Let $T \gets \Rring^{n \times l}$ with $l \le n^{10}$, and consider any efficient procedure that, given $T$, outputs a checked nonzero integer vector $v \in \Z^l$ with $\|v\|_\infty \le 2 n^{86}$ and $T v = 0 \pmod{q}$. Then there is a single-input uniform Decision-LWE test $\mathcal{B}_{\mathrm{rel}}$ running the procedure once such that
\[
  \Pr[\text{procedure succeeds}]
  \;\le\; 2\bigl(\Pr[\mathcal{B}_{\mathrm{rel}}(U, Us + e) = 1] - \Pr[\mathcal{B}_{\mathrm{rel}}(U, u) = 1]\bigr)
          + 2 n^{10} \delta_0.
\]
\end{lemma}

\begin{proof}
Given an $l$-row Decision-LWE challenge $(U, b_{\mathrm{ch}})$, set $T = U^T \in \Rring^{n \times l}$ and run the procedure on $T$ without revealing $b_{\mathrm{ch}}$. If the procedure fails, output $0$. If it returns a valid nonzero $v$ with $\|v\|_\infty \le 2n^{86}$ and $Tv = 0 \pmod{q}$, output $1$ if and only if the centered inner product $v^T b_{\mathrm{ch}} \bmod q$ has magnitude at most $2 n^{98}$.

In the real LWE case ($b_{\mathrm{ch}} = Us + e$), $v^T b_{\mathrm{ch}} = (Tv)^T s + v^T e = v^T e \pmod{q}$. By Lemma~\ref{lem:1d-sampling}, all $l \le n^{10}$ error coordinates satisfy $|e_i| \le n^2$ except with probability at most $n^{10} \delta_0$; on that event, $|v^T e| \le l \cdot 2n^{86} \cdot n^2 \le 2n^{98}$, so $\mathcal{B}_{\mathrm{rel}}$ accepts whenever the procedure succeeds and the tail event does not occur. In the uniform case ($b_{\mathrm{ch}} = u$), write $2^j = \gcd(q, v_1, \dots, v_l) \le 2n^{86}$ (since $v \ne 0$). Conditioned on $T$ and $v$, $v^T u \bmod q$ is uniform on the multiples of $2^j$ in $\Rring$, of which at most $(4n^{98} + 1)/2^j + 1$ lie in $[-2n^{98}, 2n^{98}]$. Hence the conditional acceptance probability given success is at most
\[
  \frac{4n^{98} + 1 + 2n^{86}}{q} \;<\; \frac{1}{2}.
\]
Because the procedure's success probability $p_{\mathrm{succ}}$ is identical in both worlds (it never sees $b_{\mathrm{ch}}$), we obtain
\[
  \Pr[\mathcal{B}_{\mathrm{rel}}(U, Us + e) = 1] - \Pr[\mathcal{B}_{\mathrm{rel}}(U, u) = 1]
  \;\ge\; (p_{\mathrm{succ}} - n^{10}\delta_0) - \tfrac{1}{2} p_{\mathrm{succ}}
  = \tfrac{1}{2} p_{\mathrm{succ}} - n^{10}\delta_0,
\]
yielding the stated signed bound. Independent uniform public matrices may be concatenated horizontally (padding relations with zeros), and the procedure never receives a trapdoor basis for its input matrix.
\end{proof}

\subsection{Public hashes and a depth-$a$ binary tree}\label{sec:tree}

Include five independent uniform $n$-row matrices $T_0, T_1, T_2, J_0, D_0$ over $\Rring$ of respective column widths $2a$, $4a^2$, $a + 2$, $a$, and $f(n)$. Define $H_i(v) = \bits(T_i v)$ on bit vectors of the corresponding length. To hash an arbitrary binary string $x$ via $H_2^*$, initialize state $\mathrm{st} = 0^a$, form the stream consisting of a leading delimiter bit $1$ followed by the bits of $x$, and on each step update $\mathrm{st} \gets H_2(\mathrm{st}, \mathrm{first}, \mathrm{bit})$, where $\mathrm{first} = 1$ on the leading delimiter step and $0$ thereafter.

\emph{Collision extraction.} Given two distinct bit strings $x \ne x'$ with $H_2^*(x) = H_2^*(x')$, trace both compression chains backward from the equal final state. At the first backward step where the two $(a+2)$-bit inputs differ, their difference is a nonzero vector in $\{-1, 0, 1\}^{a+2}$ in the kernel of $T_2$. If the inputs never differ while both chains remain active, equality of the first-step flags prevents one chain from exhausting before the other, forcing $x = x'$.

\emph{Certificate tree.} Consider a complete binary tree of depth $a$. Each node $\nu$ carries $2a$ independent uniform $2a$-bit secrets $z_{\nu, j, b}$ ($1 \le j \le a$, $b \in \{0, 1\}$), and its public value $P_\nu \in \{0, 1\}^{2a^2}$ is the ordered list of $H_0(z_{\nu, j, b})$. Only the root public value $P_{\mathrm{root}}$ is published. The tree is realized lazily: when first expanding a node, generate both children, hash their ordered public values via $u = H_1(P_{2\nu} \Vert P_{2\nu+1}) \in \{0, 1\}^a$, and sign the pair by revealing $(z_{\nu, j, u_j})_{j=1}^a$; reuse identical data on subsequent visits. A path $\pi$ for an $a$-bit digest $\mu$ descends according to the bits of $\mu$, outputting at each of the $a$ internal levels the pair of child public values ($4a^2$ bits) and the $a$ signature preimages ($2a^2$ bits), followed by the leaf's $z_{\mathrm{leaf}, 1, 0}$ ($2a$ bits). Thus every path has bit length
\[
  v = 6a^3 + 2a.
\]
Verification checks at each level that $H_0$ applied to each revealed $z_{\nu, j, u_j}$ matches the $(2(j-1)+u_j)$-th block of the current parent value (where $u = H_1(\text{child pair})$), selects the next parent value according to $\mu$, and verifies the leaf's first block.

\begin{lemma}[Fresh path bound]\label{lem:fresh-path}
In any execution issuing adaptive paths lazily from the tree (with at most $Q$ total generated entries), the first verified valid path for a digest $\mu$ that was never issued yields a checked nonzero kernel relation for $[T_0 \mid T_1]$ with $\|\cdot\|_\infty \le 1$, except with probability at most $Q 2^{-a}$.
\end{lemma}

\begin{proof}
We look for the first disagreement on the submitted path from the root along $\mu$. At the first level where the submitted child pair differs from the generated child pair of an already-expanded node, either both pairs have the same $H_1$ digest (giving a $T_1$ relation), or their $H_1$ digests differ at some bit $j$, so the submitted path must furnish a preimage of an unused parent entry $P_{\nu, j, 1-u_j}$. If the path reaches an unexpanded node, every entry of that node is unused; if it descends to an unvisited leaf, its leaf entry $z_{\mathrm{leaf}, 1, 0}$ is unused. This identifies the first differing pair without generating any missing descendant.

Whenever a submitted preimage $z'$ of an unused generated entry $P_{\nu, j, b} = H_0(z)$ differs from the true secret $z$, $z' - z \in \{-1, 0, 1\}^{2a} \setminus \{0\}$ gives a $T_0$ relation. To bound the exception $z' = z$, fix $T_0$, $T_1$, and all other randomness, and group the $2^{2a}$ possible secrets for that unused entry by their $a$-bit $H_0$ image. Until that entry is used, the entire execution trajectory depends on $z$ solely through $H_0(z)$, so on the branch selecting that entry while unused, at most one secret per image matches the submitted $z'$. Since there are at most $2^a$ images, the probability of $z' = z$ for that entry is at most $2^a / 2^{2a} = 2^{-a}$. Union-bounding over at most $Q$ generated entries by generation order yields the exception bound $Q 2^{-a}$ without guessing the winning query or tree level.
\end{proof}

\subsection{Ordinary and programmed headers}\label{sec:headers}

A ciphertext header is a tuple $H = (\ell, Y, E, \xi)$ consisting of the message length $\ell$, the sequence $Y$ of first ciphertext components (Section~\ref{sec:scheme}), a core $E = (N, b)$ with $N \in \Rring^{v \times n}$ and $b \in \Rring^v$, and a signed integer salt $\xi \in \Z^{f(n)}$. Using the canonical encodings of Section~\ref{sec:keygen}, define
\[
  \alpha = H_2^*\bigl(\enc(\ell, Y, E)\bigr) \in \{0, 1\}^a,
  \qquad
  \mu = \bits(D_0 \xi + J_0 \alpha) \in \{0, 1\}^a.
\]
In an \emph{ordinary} header, $E = (N, b)$ consists of uniform ring elements and $\xi$ has independent honest width-$X$ coordinates. Given a private uniform key $\sigma \in \Rring^n$, define the candidate path $\pi \in \{0, 1\}^v$ by setting $\pi_i = 1$ if the least nonnegative representative of $b_i - N_i \sigma \pmod{q}$ lies in $[q/4, 3q/4)$, and $\pi_i = 0$ otherwise. The private predicate $p_H \in \{0, 1\}$ is set to $p_H = 0$ if $\pi$ verifies for $\mu$ against $(P_{\mathrm{root}}, T_0, T_1)$, and $p_H = 1$ otherwise.

In a \emph{programmed} header, $D_0$ is generated with its short kernel basis via Lemma~\ref{lem:salt-basis} ($t = n$). To issue a programmed header for $(\ell, Y)$: pick $\mu \gets \{0, 1\}^a$ uniformly, issue its tree path $\pi$, draw $N \gets \Rring^{v \times n}$, sample bounded width-$n$ noise $\eta_i$ with $|\eta_i| \le n^2$ (cutoff $n^2$), set
\[
  b = N \sigma + \eta + (q/2)\pi \pmod{q},
\]
compute $\alpha = H_2^*(\enc(\ell, Y, E))$, and sample $\xi$ via Lemma~\ref{lem:lattice-sampling} on the coset $D_0 \xi = \res(\mu) - J_0 \alpha \pmod{q}$. Opening reveals the core bits $(N, b)$ directly and the conditional honest salt tapes of Lemma~\ref{lem:1d-sampling}. Since $n^2 < q/4$, every programmed header satisfies $p_H = 0$ with certainty.

\begin{lemma}[Simultaneous header programming]\label{lem:header-prog}
In any game whose oracle and simulation operations do not use $\sigma$, switching all issued headers jointly from ordinary to programmed costs at most one single-input Decision-LWE distinguishing gap plus at most $8 Q^2 \delta$ in statistical distance. The same applies when the game outputs any efficiently detectable public event.
\end{lemma}

\begin{proof}
To choose the digest before the salt, we replace uniform $D_0$ by the basis law of Lemma~\ref{lem:salt-basis}, costing $g(n) 2^{-2n}$. With an independent uniform core $E$, switching from drawing honest independent $\xi$ (inducing $\mu = \bits(D_0\xi + J_0\alpha)$) to choosing $\mu \gets \{0, 1\}^a$ first and sampling $\xi$ conditionally via Lemma~\ref{lem:lattice-sampling} plus honest interval tapes costs per header at most $f(n)\delta_0$ (to unbounded honest $\xi$), $\delta_0$ (syndrome uniformity), $(f(n) + 1)\delta_0$ (finite lattice sampler), and $f(n)2^{-n^2}$ (tape intervals). We now issue the tree path $\pi$ for $\mu$ and construct each core from $v$ fresh rows $(N, b_{\mathrm{raw}})$ of a single Decision-LWE challenge by setting $b = b_{\mathrm{raw}} + (q/2)\pi \pmod{q}$. On a uniform challenge, $b$ remains independent uniform given all prior state and $\pi$; on a real LWE challenge, $(N, b)$ equals the programmed core up to the error-cutoff distance $v \delta_0$ per header. Neither path generation nor salt sampling requires $\sigma$. Summing over at most $Q$ headers yields statistical overhead at most $g(n) 2^{-2n} + Q[(2f(n) + 2 + v)\delta_0 + f(n) 2^{-n^2}] \le 8 Q^2 \delta$.
\end{proof}

\begin{lemma}[Header collision implies a checked relation]\label{lem:header-coll}
Any two distinct valid headers $H = (\ell, Y, E, \xi) \ne H' = (\ell', Y', E', \xi')$ sharing the same digest $\mu = \mu'$ yield a checked nonzero integer relation for $[T_2 \mid D_0 \mid J_0]$ of $\ell_\infty$-norm at most $2 n^{86}$.
\end{lemma}

\begin{proof}
If $(\ell, Y, E) \ne (\ell', Y', E')$ and $\alpha = \alpha'$, backward tracing of $H_2^*$ extracts a nonzero $T_2$ relation in $\{-1, 0, 1\}^{a+2}$. Otherwise $(\xi, \alpha) \ne (\xi', \alpha')$, and $D_0(\xi - \xi') + J_0(\alpha - \alpha') = 0 \pmod{q}$. Because every valid salt coordinate satisfies $|\xi_i| \le n^{86}$, the nonzero integer difference $(\xi - \xi', \alpha - \alpha')$ has maximum magnitude at most $2 n^{86}$.
\end{proof}

\section{The Second Ciphertext Component}\label{sec:second-component}

\subsection{Canonical deterministic decision-program compiler}\label{sec:program}

Encryption and decryption must agree on a matrix, not just on a Boolean function. Equivalent programs can give different matrices in~\eqref{eq:node-eval}. We fix both the program and its inputs: $\mathsf{CompileProg}$ runs in the context of $\mathrm{pk}$, which we omit from the displayed arguments. In particular $T_2$ determines the hash of $\enc(\ell,Y,E)$, and $D_0,J_0$ give $\mu=\bits(D_0\xi+J_0\alpha)$ as in Section~\ref{sec:headers}. Equivalently the caller supplies this digest with the displayed arguments. The header alone need not determine it.

\begin{proposition}[Canonical deterministic compiler for $p_H$]\label{prop:canonical-dag}
Given a parsed public header $H = (\ell, Y, E, \xi)$ and public verification parameters $(P_{\mathrm{root}}, T_0, T_1)$, there is a unique deterministic polynomial-time compiler $\mathsf{CompileProg}(H, P_{\mathrm{root}}, T_0, T_1)$ producing a layered acyclic binary decision program $\mathcal{P}_H$ that computes $p_H(\sigma) \in \{0, 1\}$ by querying individual bits of $\sigma \in \{0, 1\}^a$, has two unique terminal sinks $\PASS$ (output $0$) and $\FAIL$ (output $1$), has polynomially many states in $n$, and makes at most
\[
  L_{\max} = a\bigl(a^2(4a^2 + 2an + nk) + 2an + nk\bigr) < n^{20}
\]
bit queries along every root-to-sink path.
\end{proposition}

\begin{proof}
Recall that $\mu = \bits(D_0 \xi + J_0 \alpha)$, the tree descent directions, $P_{\mathrm{root}}$, $T_0$, $T_1$, and $E = (N, b)$ are all publicly determined by $H$ and the public key. Each bit $\pi_\iota$ of the candidate path $\pi \in \{0, 1\}^v$ is computed by the canonical inner-product subroutine $\mathsf{ReadBit}(\iota)$: initialize a modular accumulator $\mathrm{acc}_1 \gets b_\iota \bmod q$; iterate over $(l, r) \in \{1, \dots, n\} \times \{0, \dots, k-1\}$ in lexicographic order, querying bit $i = (l-1)k + r$ of $\sigma$ and replacing $\mathrm{acc}_1 \gets (\mathrm{acc}_1 - 2^r N_{\iota, l}) \bmod q$ whenever that bit is $1$; after the final query, output $\pi_\iota = 1$ if $\mathrm{acc}_1 \in [q/4, 3q/4)$ and $0$ otherwise.

Fix the following deterministic evaluation schedule over tree levels $\tau = 0, 1, \dots, a$:
\begin{enumerate}
\item For each internal level $\tau \in \{0, \dots, a-1\}$ in increasing order, and each signature index $j \in \{1, \dots, a\}$ in increasing order:
  \begin{enumerate}
  \item \emph{Selector bit $u_j$.} Write $j - 1 = s_0 k + r_0$ ($0 \le s_0 < n$, $0 \le r_0 < k$) so that $u_j$ is bit $r_0$ of row $s_0$ of $T_1 \cdot \mathrm{pair}_\tau \bmod q$. Initialize a second modular accumulator $\mathrm{acc}_0 \gets 0$. Scan $m = 0, 1, \dots, 4a^2 - 1$ in increasing order: if $T_1[s_0, m] \equiv 0 \pmod{q}$, skip $m$; otherwise run $\mathsf{ReadBit}(\iota(\tau, m))$ on the path index $\iota(\tau, m)$ of bit $m$ of $\mathrm{pair}_\tau$ and update $\mathrm{acc}_0 \gets (\mathrm{acc}_0 + \pi_\iota T_1[s_0, m]) \bmod q$. After the scan, extract bit $r_0$ of $\mathrm{acc}_0$ as $u_j \in \{0, 1\}$.
  \item \emph{Entry check for $H_0(z_{\tau, j})$.} For each row $s = 0, 1, \dots, n-1$ in increasing order: initialize $\mathrm{acc}_0 \gets 0$ and scan $m = 0, \dots, 2a - 1$ in increasing order, skipping zero entries of $T_0[s, m]$ and otherwise running $\mathsf{ReadBit}$ on bit $m$ of $z_{\tau, j}$ to update $\mathrm{acc}_0 \gets (\mathrm{acc}_0 + \pi_\iota T_0[s, m]) \bmod q$. Holding the completed row value $\mathrm{acc}_0 \in \{0, \dots, q-1\}$, scan bit index $r = 0, \dots, k - 1$ in increasing order: obtain the corresponding bit of the $(2(j-1) + u_j)$-th $a$-bit block of the current parent public value (directly from $P_{\mathrm{root}}$ if $\tau = 0$, or by running $\mathsf{ReadBit}$ once on the corresponding bit of $\mathrm{pair}_{\tau-1}$ selected by $\mu_{\tau-1}$ if $\tau \ge 1$). If it differs from bit $r$ of $\mathrm{acc}_0$, transition immediately to $\FAIL$.
  \end{enumerate}
\item At the leaf level $\tau = a$, perform the exact same row-by-row, bit-by-bit check of $H_0(z_{\mathrm{leaf}})$ against the first $a$ bits of the leaf's public value inside $\mathrm{pair}_{a-1}$ (selected by $\mu_{a-1}$). Any mismatch transitions immediately to $\FAIL$; completing row $n-1$, bit $k-1$ without mismatch transitions to $\PASS$.
\end{enumerate}

At every point in this schedule, the live non-terminal state is completely specified by the fixed-length canonical tuple
\[
  \mathsf{st} = (\mathrm{phase}, \tau, j, s, r, m, l, r_{\sigma}, u_j, \mathrm{acc}_0, \mathrm{acc}_1),
\]
where $\mathrm{phase} \in \{0, 1, 2, 3\}$ identifies the active sub-step (selector scan, $H_0$ row scan, parent-bit comparison, or leaf check), the loop indices have polynomial ranges bounded by $4a^2$, $n$, $k$, $a$, $u_j \in \{0, 1\}$, and only \emph{two} modular accumulators $\mathrm{acc}_0, \mathrm{acc}_1 \in \{0, \dots, q-1\}$ are live. Because $q = n^{256}$ is strictly polynomial in $n$, the total number of syntactically valid tuples is polynomial in $n$.

The compiler $\mathsf{CompileProg}$ constructs $\mathcal{P}_H$ deterministically layer by layer. Starting from the initial tuple at the first bit query (folding all deterministic public transitions eagerly until either a bit query on $\sigma$ or a terminal sink $\PASS/\FAIL$ is reached), at each query depth $t = 0, 1, \dots, L_{\max} - 1$ the compiler iterates over the active layer's nodes in canonical lexicographic tuple order, computes the two successor states for bit answers $0$ and $1$ (again eagerly folding deterministic public transitions), merges all occurrences of identical canonical tuples into a single node in layer $t + 1$, and redirects all accepting or rejecting transitions to the two canonical sinks $\PASS$ (output $0$) and $\FAIL$ (output $1$). Each non-terminal node queries the unique bit index $(l-1)k + r_{\sigma}$ recorded in its tuple.

The number of $\mathsf{ReadBit}$ invocations is at most $4a^2 + 2an + nk$ per $(\tau, j)$ pair across $a^2$ pairs plus $2an + nk$ at the leaf, and each $\mathsf{ReadBit}$ performs $a = nk$ bit queries, giving path depth at most $L_{\max} = a\bigl(a^2(4a^2 + 2an + nk) + 2an + nk\bigr) < n^{20}$ (since $a \le n^2$). The public key and $H$ fix $\mu$, so all parties compile the same graph from $(H,\mu,P_{\mathrm{root}},T_0,T_1)$. The polynomial bound is asymptotic: two live residue registers alone allow $q^2=n^{512}$ pairs of values.
\end{proof}

\subsection{Public matrix evaluation and dual inversion clearance}\label{sec:pub-eval}

The public key includes $a$ matrices $B_1, \dots, B_a \in \Rring^{g \times d}$. Honest key generation samples each $B_i$ independently and uniformly. In the proof and ideal simulator, they are instead generated with the private certificate key $\sigma$ as
\[
  B_i = R_i L + \sigma_i^{\mathrm{bit}} G \pmod{q}, \qquad R_i \gets [0, n)^{g \times m},
\]
where $\sigma_i^{\mathrm{bit}} \in \{0, 1\}$ is the $i$-th bit of $\sigma$. When $L$ is uniform, Lemma~\ref{lem:short-products} implies that the joint distribution of $(L, \sigma, B_1, \dots, B_a)$ (hiding $R_1, \dots, R_a$) is within total variation distance $a g 2^{-2d}$ of uniform $B_i$.

A program query has zero-based index $i=(l-1)k+r\in\{0,\ldots,a-1\}$. It reads bit $r$ of coordinate $l$ (least significant bit first), namely $\sigma_{i+1}^{\mathrm{bit}}$, and selects $B_{i+1}$ publicly and $R_{i+1}$ privately. In the node formulas write $j=i+1$. Given the program of Proposition~\ref{prop:canonical-dag}, set $Z_{\PASS}=0^{g\times d}$ and $Z_{\FAIL}=G$. At a node with child matrices $Z_0,Z_1$, compute bottom-up
\begin{equation}\label{eq:node-eval}
  Z = Z_0 + D(Z_1 - Z_0) B_j \pmod{q}.
\end{equation}
The root gives $Z_H\in\Rring^{g\times d}$. In the private evaluation below, $\mathcal{P}_H$ denotes this publicly evaluated DAG, including both child matrices at every internal node. They can also be recomputed from the program and $\mathrm{pk}$; the secret matrices alone do not specify them.

\begin{lemma}[Evaluation invariant and dual inversion clearance]\label{lem:pub-eval}
For \emph{every} matrix $L \in \Rring^{m \times d}$ and every programmed key $B_i = R_i L + \sigma_i^{\mathrm{bit}} G$, the bottom-up evaluation~\eqref{eq:node-eval} satisfies $Z_H = R_H L + p_H(\sigma) G \pmod{q}$ for an integer matrix $R_H \in \Z^{g \times m}$ computable from $(\mathcal{P}_H, \sigma, R_1, \dots, R_a)$ with
\[
  \|R_H\|_{\max} \;\le\; L_{\max} g n^2 \;\le\; n^{25}.
\]
Consequently, whenever ciphertext errors satisfy $\|e_0\|_{\max}, \|e_1\|_{\max} \le n^6 W = n^{134}$, both the $R_0$-inversion residual $e_{0,\mathrm{bot}} - R_0 e_{0,\mathrm{top}}$ and the $R_H$-inversion residual $e_1 - R_H e_0$ have maximum entry magnitude at most
\begin{equation}\label{eq:residual-margin}
  (1 + m n^{25}) n^{134} \;<\; n^{163} \;<\; \frac{q}{2n}.
\end{equation}
\end{lemma}

\begin{proof}
We maintain the invariant $Z_{\nu} = R_{\nu} L + p_{\nu}(\sigma) G \pmod{q}$ inductively from sinks to root. At the sinks $\PASS$ and $\FAIL$, set $R_{\PASS} = R_{\FAIL} = 0$, matching $p_{\PASS} = 0$ and $p_{\FAIL} = 1$. At an internal node $\nu$ querying bit $i$ (matrix index $j=i+1$) with successors $\nu_0, \nu_1$, define over the integers
\[
  R_{\nu} = R_{\nu_{\sigma_j^{\mathrm{bit}}}} + D(Z_{\nu_1} - Z_{\nu_0}) R_j.
\]
Using $D(Z_{\nu_1} - Z_{\nu_0}) G = Z_{\nu_1} - Z_{\nu_0}$ modulo $q$, substituting $B_j = R_j L + \sigma_j^{\mathrm{bit}} G$ into~\eqref{eq:node-eval} gives
\begin{align*}
  Z_{\nu}
  &= Z_{\nu_0} + \sigma_j^{\mathrm{bit}}(Z_{\nu_1} - Z_{\nu_0}) + D(Z_{\nu_1} - Z_{\nu_0}) R_j L \\
  &= Z_{\nu_{\sigma_j^{\mathrm{bit}}}} + D(Z_{\nu_1} - Z_{\nu_0}) R_j L
   = R_{\nu} L + p_{\nu_{\sigma_j^{\mathrm{bit}}}}(\sigma) G \pmod{q}.
\end{align*}
Because $D(Z_{\nu_1} - Z_{\nu_0})$ has $g$ columns with entries in $[0, n)$ and $R_j$ has entries in $[0, n)$, each transition along the unique path taken by $\sigma$ adds at most $g n^2$ to any entry of $R_\nu$. Only the path length $L_{\max} < n^{20}$ enters the bound, not the size of the DAG. Thus $\|R_H\|_{\max} \le n^{20} g n^2 \le n^{25}$ (since $g = 256d \le 512n$ and $512 n^3 \le n^5$). For any errors bounded by $n^{134}$, $\|e_1 - R_H e_0\|_{\max} \le (1 + m n^{25}) n^{134} < n^{163} < q/(2n)$ (and the $R_0$ bound is even tighter since $\|R_0\|_{\max} < n$). Thus, when $p_H = 1$, Lemma~\ref{lem:inversion} recovers $x$ from $(y, y')$ using $R_H$ for arbitrary $L$; when $p_H = 0$, $Z_H = R_H L$ carries no gadget term.
\end{proof}

\section{The Public-Key Encryption Scheme}\label{sec:scheme}

\subsection{Algebraic field tower and one-time authentication}\label{sec:auth}

The header fixes the first component. A one-time tag binds the rest of the ciphertext, and the sender's tape will reveal the tag key on opening. We specify the field representation so that the same bits always give the same key.

Because $n$ is a power of two, we construct an explicit finite field $K \cong \F_{2^n}$ with canonical $n$-bit representations by iterated quadratic extension. Begin with $K_1 = \F_2$ and distinguished element $t_1 = 1$. Given $K_j$ of degree $j$ over $\F_2$ with absolute trace $\Tr_j(t_j) = \sum_{i=0}^{j-1} t_j^{2^i} = 1$, adjoin a root $u_j$ of $X^2 + X + t_j$ to form $K_{2j} = K_j[u_j]$ and set $t_{2j} = t_j u_j$.

\begin{lemma}[Field tower and polynomial MAC]\label{lem:auth}
Every stage $K_{2j}$ is a field of size $2^{2j}$ with $\Tr_{2j}(t_{2j}) = 1$, and arithmetic in $K = K_n$ runs in polynomial time in $n$. For independent uniform $u, v' \gets K$, parse a bit string of known length into $n$-bit blocks $D_1, \dots, D_l \in K$ (with trailing zero padding) and define
\begin{equation}\label{eq:mac}
  \tau = v' + \sum_{i=1}^l D_i u^i \in K.
\end{equation}
Given a single string $D$ and its tag $\tau$, the key $u$ remains uniform, and for any distinct string $D' \ne D$ of the same length and any candidate tag $\tau' \in K$, $\Pr[\tau' = v' + \sum_{i=1}^l D'_i u^i \mid \tau] \le l 2^{-n}$.
\end{lemma}

\begin{proof}
In $K_j$, every $x$ satisfies $x^{2^j} = x$ (by Lagrange's theorem on $K_j^\times$), hence $\Tr_j(x^2 + x) = 0$. Since $\Tr_j(t_j) = 1$, $X^2 + X + t_j$ has no root in $K_j$ and is irreducible, making $K_{2j}$ a field. The Frobenius map $x \mapsto x^{2^j}$ fixes $K_j$ and must send $u_j$ to the other root $u_j + 1$ (since $X^{2^j} - X$ already splits over $K_j$ and a nonzero polynomial of degree $D$ has at most $D$ roots). Pairing terms in the trace gives
\[
  \Tr_{2j}(t_j u_j) = \Tr_j\bigl(t_j u_j + (t_j u_j)^{2^j}\bigr)
  = \Tr_j\bigl(t_j(u_j + u_j + 1)\bigr) = \Tr_j(t_j) = 1.
\]
Representing $x + y u_j$ by concatenating the representations of $x$ and $y$ requires a constant number of half-size products per doubling level, giving polynomial-time arithmetic in $K = K_n$. For the MAC, conditioning on $(D, \tau)$ determines $v'$ uniquely as a function of $u$ while leaving $u$ uniform on $K$. Subtracting the tag equations for $D'$ and $D$ gives $\sum_{i=1}^l (D'_i - D_i) u^i = \tau' - \tau$, a nonzero polynomial in $u$ of degree at most $l$, which has at most $l$ roots in $K$.
\end{proof}

\subsection{Key generation and canonical formatting}\label{sec:keygen}

\begin{itemize}
\item \textbf{$\mathsf{KeyGen}(1^\lambda)$:} Sample $A \gets \Rring^{h \times d}$ and $R_0 \gets [0, n)^{g \times h}$ and set $L = \binom{A}{R_0 A + G}$ as in Section~\ref{sec:inversion}. Sample independent uniform matrices $B_1, \dots, B_a \gets \Rring^{g \times d}$ and $T_0, T_1, T_2, J_0, D_0$ as in Section~\ref{sec:tree}. Sample the root secrets $(z_{\mathrm{root}, j, b})$ to compute the root public value $P_{\mathrm{root}}$, then discard the root secrets. Output $\mathrm{pk} = (L, B_1, \dots, B_a, T_0, T_1, T_2, J_0, D_0, P_{\mathrm{root}})$ and $\mathrm{sk} = (R_0, \mathrm{pk})$.
\end{itemize}
Excluding deterministic public parameters, the public key bit length is
\[
  |\mathrm{pk}| = k\bigl(md + agd + n(2a + 4a^2 + a + 2 + a + f(n))\bigr) + 2a^2.
\]

\paragraph{Canonical encoding and strict parsing.}
For an $\ell$-bit message ($\ell \ge 0$), set $l_0 = cp$ and block count $b_* = \lceil (\ell + 2n) / l_0 \rceil$. Encode $\ell$ prefix-freely by taking the most-significant-bit-first binary representation of $\ell + 1$ (of length $r_\ell = \lfloor \log_2(\ell + 1) \rfloor + 1$) preceded by $r_\ell - 1$ leading zeros, occupying $s_\ell = 2\lfloor\log_2(\ell + 1)\rfloor + 1$ bits. Encode each signed salt coordinate $\xi_i \in [-n^{86}, n^{86}]$ as its unsigned offset $\xi_i + n^{86}$ in $\lceil \log_2(2n^{86} + 1) \rceil$ bits. All other unsigned fixed-width integers are least significant bit first, matrices are row-major, and blocks appear in increasing order $j = 1, \dots, b_*$. Decryption validates prefix decoding, checks that the exact expected total bit length matches the input string before allocating or iterating, and rejects any out-of-range salt coordinate, malformed field, missing bit, or trailing bit.

\subsection{Encryption and complete tape layout}\label{sec:enc}

\begin{itemize}
\item \textbf{$\mathsf{Enc}(\mathrm{pk}, \mathsf{msg})$} for $\mathsf{msg} \in \{0, 1\}^\ell$:
  \begin{enumerate}
  \item Set $b_* = \lceil (\ell + 2n)/(cp) \rceil$. For each block $j = 1, \dots, b_*$, draw independently:
  \[
    r_j \gets \Rring^n, \quad
    z_j \in \Z^c \text{ (honest width $X$)}, \quad
    e_{0j} \in \Z^m,\ e_{1j} \in \Z^g \text{ (honest width $W$)},
  \]
  using the finite-tape sampler of Lemma~\ref{lem:1d-sampling}, and stack $x_j = (r_j, z_j)^T \in \Rring^d$. Compute $y_j = L x_j + e_{0j} \pmod{q}$ and set $Y = (y_1, \dots, y_{b_*})$.
  \item Sample an ordinary header core $E = (N, b) \gets \Rring^{v \times n} \times \Rring^v$ and an honest width-$X$ salt $\xi \in \Z^{f(n)}$, forming $H = (\ell, Y, E, \xi)$.
  \item Compute $\mu$ from $H$ and $\mathrm{pk}$. Compile the canonical program of Proposition~\ref{prop:canonical-dag} in this public context and evaluate $Z_H$ via~\eqref{eq:node-eval}. Compute $y'_j = Z_H x_j + e_{1j} \pmod{q}$ for each $j$ and set $Y' = (y'_1, \dots, y'_{b_*})$.
  \item Concatenate the $p$ low bits of each $z_{j,i} \bmod \beta$ in block-then-coordinate order to form the pad $K_* \in \{0, 1\}^{b_* cp}$. Set $C = \mathsf{msg} \oplus K_*[1..\ell]$, parse $(u, v') = K_*[\ell+1..\ell+2n] \in K^2$, ignore any remaining pad bits, and compute the MAC tag $\tau$ on the serialized pair $(Y', C)$ via~\eqref{eq:mac}.
  \item Output $\mathrm{ct} = (H, Y', C, \tau)$.
  \end{enumerate}
\end{itemize}

The \emph{complete encryption tape} consists, in order, for each block $j = 1, \dots, b_*$, of the $nk$ bits of $r_j$ followed by the $P$-bit honest interval tapes for each coordinate of $z_j, e_{0j}, e_{1j}$, followed by the $v(n+1)k$ bits of $E = (N, b)$ and the $f(n)$ honest $P$-bit interval tapes for $\xi$. Its exact length is $b_*[nk + (c + M)P] + v(n+1)k + f(n)P$ bits. There are no hidden sender coins.

\subsection{Decryption, perfect correctness, and ciphertext expansion}\label{sec:dec}

\begin{itemize}
\item \textbf{$\mathsf{Dec}(\mathrm{sk}, \mathrm{ct})$:} Strictly parse $\mathrm{ct} = (H, Y', C, \tau)$ with $H = (\ell, Y, E, \xi)$, rejecting malformed strings. With $\mathrm{pk}$ from $\mathrm{sk}$, compute $\mu$, compile $\mathcal{P}_H$ canonically and compute $Z_H$. For each block $j = 1, \dots, b_*$, recover $x_j = (r_j, z_j)^T \in \Rring^d$ from $y_j$ using $R_0$ and Lemma~\ref{lem:inversion}. Check that the centered $z_j$, the centered residual $y_j - L x_j$, and the centered residual $y'_j - Z_H x_j$ satisfy
\[
  \|z_j\|_{\max} \le n^{86}, \qquad
  \|y_j - L x_j\|_{\max} \le n^{134}, \qquad
  \|y'_j - Z_H x_j\|_{\max} \le n^{134}.
\]
Reconstruct $K_*$ from the low $p$ bits of each $z_{j,i} \bmod \beta$, extract $(u, v') = K_*[\ell+1..\ell+2n]$, verify~\eqref{eq:mac} on $(Y', C)$ against $\tau$, and output $C \oplus K_*[1..\ell]$. Reject ($\bot$) on any failed check.
\end{itemize}

\begin{proposition}[Perfect correctness, dual inversion equivalence, and sizes]\label{prop:correctness-sizes}
\begin{enumerate}
\item Every ciphertext generated by $\mathsf{Enc}(\mathrm{pk}, \mathsf{msg})$ on any valid random tape (including for $\ell = 0$) is accepted by $\mathsf{Dec}(\mathrm{sk}, \cdot)$ and decrypts to $\mathsf{msg}$ with probability $1$.
\item In any game where both $R_0$ and a programmed representation $Z_H = R_H L + G$ (i.e., $p_H = 1$) exist, replacing $R_0$-inversion of $y_j$ by $R_H$-inversion of $(y_j, y'_j)$ (while retaining the exact same bound and MAC checks) produces the \emph{exact same output on every bit string}.
\item Writing $s_\xi = f(n)\lceil \log_2(2n^{86} + 1)\rceil$ and $s_\ell = 2\lfloor \log_2(\ell + 1)\rfloor + 1$, the exact ciphertext length in bits is
\[
  |\mathrm{ct}| = s_\ell + v(n+1)k + s_\xi + b_* M k + \ell + n.
\]
Hence the \emph{leading ciphertext expansion coefficient} (amortized ciphertext bits per message bit) is
\[
  1 + \frac{M k}{c p} = 1 + 3104\Bigl(1 + \frac{n}{c}\Bigr),
\]
with additive overhead bounded by $s_\ell + v(n+1)k + s_\xi + n + Mk + 6208n(1 + n/c)$ bits.
\end{enumerate}
\end{proposition}

\begin{proof}
Every honest coordinate lies in its honest cutoff ($|z_{j,i}| \le n^6 X = n^{86}$ and $|e_{0j,i}|, |e_{1j,i}| \le n^6 W = n^{134}$), so~\eqref{eq:residual-margin} and Lemma~\ref{lem:inversion} guarantee exact recovery of every $x_j$ and acceptance of every check. For dual inversion equivalence, any bit string accepted by either decryption algorithm admits a witness $(x_j)$ satisfying $\|y_j - Lx_j\|_{\max} \le n^{134}$ and $\|y'_j - Z_H x_j\|_{\max} \le n^{134}$; by~\eqref{eq:residual-margin} and Lemma~\ref{lem:inversion}, the other inversion algorithm must recover the exact same $x_j$ and therefore pass the exact same checks. For ciphertext size, note $M k / (cp) = 776(n+c)(256\log_2 n)/(64 c \log_2 n) = 3104(1 + n/c)$, and $b_* \le (\ell + 2n)/(cp) + 1$ gives the stated additive bound.
\end{proof}

\begin{remark}[Concrete additive overhead]\label{rem:overhead}
While $c = n$ achieves constant leading expansion coefficient $6209$ (and $c = 1$ gives $3105 + 3104n$), the fixed additive overhead is huge in concrete terms: at the minimum permitted $n = 2^{16}$, $k = 4096$, $a = 2^{28}$, and $v = 6a^3 + 2a \approx 1.16 \times 10^{26}$, so the header core $v(n+1)k$ alone occupies approximately $3.1154 \times 10^{34}$ bits. The key and header core dimensions are independent of $\ell$ and query counts, so the amortized slope approaches $1 + 3104(1 + n/c)$ as $\ell \to \infty$, but short messages experience large total expansion.
\end{remark}

\section{Joint Conditional Opening Law at the Endpoint}\label{sec:endpoint}

At the endpoint we can generate the key afresh, retaining a factorization that the column reduction need not know. We draw independently $U \gets \Rring^{m \times n}$, $S \gets \Rring^{n \times c}$, and $F \in \Z^{m \times c}$ with independent bounded width-$n$ entries (cutoff $n^2$), and set
\[
  L = [U \mid US + F] \pmod{q}, \qquad B_i = R_i L + \sigma_i^{\mathrm{bit}} G \pmod{q}.
\]
Generate $D_0$ with its salt kernel basis (Lemma~\ref{lem:salt-basis}), retain the certificate tree root secrets, issue programmed headers ($p_H = 0$, so $Z_H = R_H L$), and discard $R_0$.

\subsection{Retained integer statistics and exact factorization}\label{sec:retained}

Consider a single issued challenge ciphertext, dropping the block index $j$ where convenient. Define the retained values
\[
  u = r + Sz \pmod{q} \in \Rring^n, \qquad
  f_0 = Fz + e_0 \in \Z^m, \qquad
  f_1 = R_H F z + e_1 \in \Z^g,
\]
and stack $B = \binom{F}{R_H F} \in \Z^{M \times c}$ and $f = \binom{f_0}{f_1} \in \Z^M$. Since $Z_H = R_H L$ on a programmed header, the two ciphertext components are completely determined by $(u, f_0, f_1)$:
\begin{equation}\label{eq:retained-outputs}
  y = Uu + f_0 \pmod{q}, \qquad y' = R_H U u + f_1 \pmod{q}.
\end{equation}
The order of generation matters here. We compute $(u_j, f_{0j})$ and $y_j$ for all blocks $j$ first, then generate the header $H$ (fixing $Z_H$ and $R_H$ deterministically from $Y$, the issuer coins, and $(\sigma, R_i)$), and only then form $f_{1j}$ and $y'_j$. Holding the retained values $(u_j, f_{0j}, f_{1j})_j$, the key material, and the issuer's independent coins fixed therefore holds $R_H$ fixed as well; no independence between $R_H$ and $Y$ is assumed. The exact law in the next lemma is the conditional distribution of the conceptual unbounded draws. Its finite implementation approximates that law in total variation; the support guarantee below is deterministic.

\begin{lemma}[Conditional pad uniformity and exact resampling]\label{lem:cond-law}
In the conceptual endpoint distribution using unbounded Gaussians for $(z_j, e_{0j}, e_{1j})$, fix the key material, the issuer's coins, and all retained values $(u_j, f_j)_{j=1}^{b_*}$ prior to using the pad. Then:
\begin{enumerate}
\item The conditional distribution of $(z_1, \dots, z_{b_*})$ factors independently over blocks, with each block $z$ having density proportional to $\exp(-\|z - b\|_J^2)$, where
\begin{equation}\label{eq:metric-center}
  J = \frac{1}{X^2} I_c + \frac{1}{W^2} B^T B,
  \qquad
  b = \frac{1}{W^2} J^{-1} B^T f.
\end{equation}
\item Conditional on every realization of the retained values, the pad residue $z \bmod \beta \in [0, \beta)^c$ of each block is within total variation distance $\delta_0$ of uniform, with no factor $\beta^c$.
\item Given any prescribed residue $r_{\mathrm{pad}} \in [0, \beta)^c$, running the finite rational-metric sampler of Lemma~\ref{lem:lattice-sampling} on the translate $r_{\mathrm{pad}} + \beta \Z^c$ with metric $J$ and center $b$ is within total variation distance $(c + 1)\delta_0$ of the exact conditional law of $z$ given $(u, f, z \bmod \beta = r_{\mathrm{pad}})$.
\end{enumerate}
\end{lemma}

\begin{proof}
For each candidate $z \in \Z^c$, there is a unique full-ring witness $r = u - Sz \pmod{q}$ (of constant prior mass $q^{-n}$) and a unique integer error pair $(e_0, e_1)^T = f - Bz \in \Z^M$. Each such $(r, z, e_0, e_1)$ preserves the first outputs $Y$. This fixes the header $H$, decision program $\mathcal{P}_H$ and matrix $R_H$, so the second outputs $Y'$ also stay fixed. Because $f$ is retained \emph{over the integers}, no modular wrap-around multiplicity enters. Consequently the joint conditional weight factors over blocks, with each block carrying weight
\[
  \exp\Bigl(-\frac{\|z\|^2}{X^2} - \frac{\|f - Bz\|^2}{W^2}\Bigr)
  = \exp\bigl(-\|z - b\|_J^2\bigr) \cdot \exp\Bigl(-\frac{\|f\|^2}{W^2} + \|b\|_J^2\Bigr),
\]
where the second factor is independent of $z$ and its residue modulo $\beta$.

To invoke Lemma~\ref{lem:lattice-sampling} on the lattice basis $\beta I_c$, note that $\|F\|_{\max} \le n^2$, $\|R_H\|_{\max} \le n^{25}$, and $m < n^2$, so $\|B\|_{\max} \le m n^{25} n^2 \le n^{30}$ and $\|B\| \le \sqrt{Mc}\, n^{30} \le n^{34}$ (using $M < n^2$ and $c \le n$). Therefore each basis vector $\beta e_i$ satisfies
\[
  \|\beta e_i\|_J \;\le\; \beta\Bigl(\frac{1}{X} + \frac{\|B\|}{W}\Bigr)
  \;\le\; n^{64}\Bigl(n^{-80} + n^{34 - 128}\Bigr)
  \;<\; \frac{1}{n}.
\]
Because $J \succeq I_c / X^2$, the $J$-distance of $\beta e_i$ to the span of earlier basis vectors is at least $\beta / X = n^{-16} \ge 1/W$. Lemma~\ref{lem:lattice-sampling} immediately yields both the $\delta_0$ uniformity of $z \bmod \beta$ across all $\beta^c$ translates and the $(c+1)\delta_0$ closeness of the finite resampler on any prescribed translate $r_{\mathrm{pad}} + \beta \Z^c$. (For $c = 1$, this reduces to a one-dimensional arithmetic progression.)
\end{proof}

\subsection{Bounded-support all-target opening algorithm}\label{sec:all-target}

Closeness in distribution does not guarantee a valid tape for every target. The simulator leaves room inside the honest cutoff by starting with narrower dummy draws. At issuance it knows only the lengths.
\begin{enumerate}
\item For each block $j = 1, \dots, b_*$, draw dummy $r_j \gets \Rring^n$ and dummy coordinates $z_j, e_{0j}, e_{1j}$ from the finite samplers of Lemma~\ref{lem:1d-sampling} with the \emph{narrower cutoff} of $n$ widths ($|z_{j,i}| \le n X$, $|e_{0j,i}|, |e_{1j,i}| \le n W$). Compute $(u_j, f_{0j})$ and $y_j$ via~\eqref{eq:retained-outputs}, issue the programmed header $H$ (fixing $Z_H, R_H$), compute $f_{1j}$ and $y'_j$, and discard the dummy $(r_j, z_j, e_{0j}, e_{1j})$.
\item Draw $C \gets \{0, 1\}^\ell$ and authentication keys $(u_{\mathrm{mac}}, v'_{\mathrm{mac}}) \gets K^2$ (plus any unused tail pad bits) uniformly, compute the MAC tag $\tau$ on $(Y', C)$, and output $\mathrm{ct} = (H, Y', C, \tau)$.
\item Upon opening to any target message $\mathsf{msg} \in \{0, 1\}^\ell$, define the target pad $K_*$ by setting $K_*[1..\ell] = \mathsf{msg} \oplus C$ and keeping the remaining bits fixed. For each block $j$, let $r_{\mathrm{pad}, j} \in [0, \beta)^c$ be the prescribed residue from $K_*$, sample $z'_j \in r_{\mathrm{pad}, j} + \beta\Z^c$ using Lemma~\ref{lem:lattice-sampling} with $(J, b_j)$ from~\eqref{eq:metric-center}, set
\[
  r'_j = u_j - S z'_j \pmod{q}, \qquad (e'_{0j}, e'_{1j})^T = f_j - B z'_j,
\]
and construct the complete encryption tape using the ring bits of $r'_j$, the honest interval tapes (Lemma~\ref{lem:1d-sampling}) of $z'_j, e'_{0j}, e'_{1j}$, the core bits $E$, and the conditional honest salt tapes of $\xi$.
\end{enumerate}

\begin{proposition}[Deterministic all-target re-encryption support]\label{prop:all-target}
For every realization of the bounded dummy draws and every same-length target message $\mathsf{msg} \in \{0, 1\}^\ell$, every draw of the finite resampler above satisfies $\|z'_j\| / X \le 3n^2 < n^6$ and $\|f_j - B z'_j\| / W \le 3n^2 < n^6$. Consequently, every required honest tape interval exists, and running $\mathsf{Enc}(\mathrm{pk}, \mathsf{msg})$ on the opened tape deterministically reproduces the exact ciphertext $\mathrm{ct}$.
\end{proposition}

\begin{proof}
For any bounded dummy draw, $\|z_j\| \le \sqrt{c}\, n X \le n^2 X$ and $\|(e_{0j}, e_{1j})\| \le \sqrt{M}\, n W \le n^2 W$, so
\[
  \|f_j\| \;\le\; \|B\|\,\|z_j\| + \|(e_{0j}, e_{1j})\|
  \;\le\; n^{34} n^2 X + n^2 W \;\le\; 2 n^2 W.
\]
Because $b_j$ minimizes the quadratic objective $\|z\|^2 / X^2 + \|f_j - Bz\|^2 / W^2$, evaluating at $z = 0$ shows
\[
  \frac{\|b_j\|^2}{X^2} + \frac{\|f_j - B b_j\|^2}{W^2} \;\le\; \frac{\|f_j\|^2}{W^2} \;\le\; 4 n^4,
\]
whence $\|b_j\|/X \le 2n^2$ and $\|f_j - B b_j\|/W \le 2n^2$. Lemma~\ref{lem:lattice-sampling} deterministically enforces $\|z'_j - b_j\|_J \le n\sqrt{c} \le n^2$, which separately bounds $\|z'_j - b_j\|/X \le n^2$ and $\|B(z'_j - b_j)\|/W \le n^2$. By the triangle inequality,
\[
  \frac{\|z'_j\|}{X} \;\le\; 3n^2 < n^6, \qquad
  \frac{\|f_j - B z'_j\|}{W} \;\le\; 3n^2 < n^6.
\]
Every coordinate thus lies strictly within its honest cutoff, so all honest tape intervals are nonempty,~\eqref{eq:retained-outputs} holds identically with $(r'_j, z'_j, e'_{0j}, e'_{1j})$, and the residue modulo $\beta$ matches $K_*$.
\end{proof}

\section{Single-Execution Security Proof}\label{sec:proof}

We include the message sampler $\mathcal{M}$ and final distinguishing test $\mathcal{D}$ in the efficient environment. The oracle first rejects malformed inputs and always excludes exact challenges. A query has a \emph{copied header} if its entire tuple $(\ell, Y, E, \xi)$ matches an issued header and a \emph{fresh header} otherwise (in particular before issuance). Since $N \in \Rring^{v \times n}$ is independent uniform for each ordinary or programmed challenge, a header repeats with probability at most $Q^2 q^{-vn}$ per game. We stop intermediate comparisons on a repeat and use the first match in the total simulator. Removing the stop at both endpoints costs $2 Q^2 q^{-vn}$.

\subsection{Hybrid sequence to the shared-base switch}\label{sec:hybrids}

From $\mathrm{Real}$ (Game~$0$) through the column switch, the experiment knows the messages and payload tapes. What changes first is how it decrypts.

\begin{enumerate}
\item \textbf{Game~1 (Remember challenge witnesses).} For a query copying the header of $\mathrm{ct}_i$, the oracle uses the stored vectors $(x_j)$ of $\mathrm{ct}_i$ directly to check the coordinate and residual bounds and the MAC tag~\eqref{eq:mac}, returning the decrypted message or $\bot$. Fresh headers still use $R_0$-inversion. Because $Y$ is part of the header and $R_0$-inversion recovers $x_j$ uniquely from $y_j$ on accepted inputs, Game~1 is identically distributed to Game~0.

\item \textbf{Game~2 (Program all challenge headers).} We retain the certificate tree secrets and program all challenge headers by Lemma~\ref{lem:header-prog}, keeping $B_1, \dots, B_a$ independent uniform. Neither $R_0$-decryption nor witness-based copied-header checks use $\sigma$, and openings reveal the actual challenge vectors together with the programmed core and conditional honest salt tapes. By Lemma~\ref{lem:header-prog}, this step costs at most $\epsilon$ plus $8 Q^2 \delta$.

\item \textbf{Game~3 (Reject fresh headers with $p_H = 0$).} The oracle now rejects every fresh header with $p_H = 0$. The games can first disagree only on the event $\mathsf{Bad}$ that $\mathcal{A}$ ever submits a fresh-header query with $p_H = 0$ in Game~2. We split $\mathsf{Bad} = \mathsf{Bad}_{\mathrm{old}} \cup \mathsf{Bad}_{\mathrm{new}}$ according to whether its digest $\mu$ already appeared among the issued challenge headers or is new:
  \begin{itemize}
  \item \emph{Issued digest ($\mathsf{Bad}_{\mathrm{old}}$).} A fresh header with an already-issued digest entails a publicly observable distinct-header collision on $\mu$, which is detectable without knowing $\sigma$ or computing $p_H$. Reversing Step~2 with this public collision event as output costs at most $\epsilon + 8 Q^2 \delta$ (Lemma~\ref{lem:header-prog}). In the resulting ordinary-header game, $[T_2 \mid D_0 \mid J_0]$ is uniform of column width $a + 2 + f(n) + a < n^{10}$ (and no salt basis is needed), so embedding it in Lemma~\ref{lem:relation} and extracting the first observed collision via Lemma~\ref{lem:header-coll} bounds $\Pr[\mathsf{Bad}_{\mathrm{old}}]$ by $2\epsilon + 2n^{10}\delta_0$ plus the reversal cost, totaling at most $3\epsilon + 8Q^2\delta + 2n^{10}\delta_0$.
  \item \emph{New digest ($\mathsf{Bad}_{\mathrm{new}}$).} In Game~2 itself (with known $\sigma$ and an independent salt basis for $D_0$), embed a uniform challenge matrix as $[T_0 \mid T_1]$ of width $2a + 4a^2 < n^{10}$ inside Lemma~\ref{lem:relation}, stop at the first fresh query with $p_H = 0$ and a new digest, decrypt its valid tree path $\pi$ using $\sigma$, and extract a relation via Lemma~\ref{lem:fresh-path}. This bounds $\Pr[\mathsf{Bad}_{\mathrm{new}}]$ by $2\epsilon + 2n^{10}\delta_0 + Q 2^{-a}$.
  \end{itemize}
  Coupling Game~2 and Game~3 until $\mathsf{Bad}$ occurs shows that Step~3 costs at most $5\epsilon$ plus the stated statistical errors, without ever guessing an opening, query, or tree level.

\item \textbf{Game~4 (Install private $B_i$ representations).} We generate $B_i = R_i L + \sigma_i^{\mathrm{bit}} G$ using the issuer's $\sigma$ and fresh $R_i \gets [0, n)^{g \times m}$, still retaining $R_0$ for fresh queries. Conditioned on $(L, \sigma)$, the variation distance between the uniform and programmed laws of $(B_1, \dots, B_a)$ is a $[0, 1]$-valued function $d(L, \sigma)$ independent of $R_0$ (since $R_0$ does not enter the $B_i$ transition once $L$ is fixed). Under uniform $L$, $\E[d(L, \sigma)] \le a g 2^{-2d}$ by Lemma~\ref{lem:short-products}. Changing the marginal of $L$ from uniform to the trapdoor distribution of Section~\ref{sec:inversion} shifts the expectation of a $[0, 1]$-valued function by at most $\Delta(L, \mathrm{Unif}) \le g 2^{-2d}$. Thus Game~4 differs from Game~3 by at most $(a + 1) g 2^{-2d}$, even while retaining $R_0$.

\item \textbf{Game~5 (Switch fresh-header inversion and erase $R_0$).} For each fresh header with $p_H = 1$, decryption switches from $R_0$-inversion of $y_j$ to $R_H$-inversion of $(y_j, y'_j)$, keeping all checks identical. By Proposition~\ref{prop:correctness-sizes}, this change is \emph{exact} on every bit string. Since fresh headers with $p_H = 0$ are rejected and copied headers use stored witnesses, $R_0$ is never used again. We can thus erase $R_0$ and replace $L$ by an independent uniform matrix in $\Rring^{m \times d}$ at statistical cost $g 2^{-2d}$. Every subsequent key and oracle step is generated from $L$ and independent randomness.

\item \textbf{Game~6 (Switch the last $c$ columns of $L$).} Write the uniform matrix as $L = [U \mid V]$ with $U \in \Rring^{m \times n}$ and $V \in \Rring^{m \times c}$. We replace the $c$ columns of $V$ one by one with independent samples $U s_r + F_r$ (bounded width-$n$ errors $F_r$). A single uniform reduction $\mathcal{B}_{\mathrm{col}}$ suffices. It draws $r \gets \{1, \dots, c\}$ using $\log_2 c$ fair bits, places the $m$-row Decision-LWE challenge $(U, b_{\mathrm{ch}})$ as $U$ and column $r$ of $V$, generates columns $1, \dots, r-1$ as $U s_i + F_i$ with fresh secrets and bounded errors, and draws columns $r+1, \dots, c$ uniformly. It computes $B_i = R_i L + \sigma_i^{\mathrm{bit}} G$ from this $L$ and runs Game~5. Openings still use the actual messages and payload tapes with the programmed core and conditional salt tapes of Game~2. Stored payload witnesses suffice for copied headers. Neither a trapdoor for $U$ nor a factorization of $b_{\mathrm{ch}}$ is needed. For bounded input errors, the signed difference of average acceptances equals $(\Pr[\text{Game~6} = 1] - \Pr[\text{Game~5} = 1]) / c$ by exact telescoping; replacing unbounded LWE errors by cutoff-$n^2$ errors adds at most $m \delta_0$ to the single test, giving total step cost at most $c \epsilon + c m \delta_0$. For $c = 1$, this is a single $m$-row vector LWE challenge. Only in a fresh realization of Game~6, not by factoring the embedded column, is the endpoint key generated with \emph{known} $(S, F)$ as in Section~\ref{sec:endpoint}.
\end{enumerate}

\subsection{Copied headers before and after opening}\label{sec:copied}

\begin{enumerate}
\setcounter{enumi}{6}
\item \textbf{Game~7 (Endpoint resampling of pads and witnesses).} We still know the messages. By Lemma~\ref{lem:cond-law} and Proposition~\ref{prop:all-target} we can now change the explanation of each challenge at the endpoint of Game~6. We generate the retained statistics $(u_j, f_j)$ with bounded dummy draws, draw independent uniform pads $K_*$ (hence uniform $C$ and independent uniform MAC keys $(u_{\mathrm{mac}}, v'_{\mathrm{mac}})$), resample witnesses $(r'_j, z'_j, e'_{0j}, e'_{1j})$ conditioned on the message-determined pad $K_*$ and retained data, and use these resampled witnesses and their honest interval tapes for all openings and copied-header checks. Conditioned on pre-issuance states and issuer coins, each block transitions from honest values to unbounded values ($(c+M)\delta_0$), to uniform pad and resampled witness ($\delta_0 + (c+1)\delta_0$), back to bounded dummy retained data ($(c+M)\delta_0$), plus honest interval tape regeneration ($(c+M)2^{-n^2}$), totaling at most $[2(c+M) + c + 2]\delta_0 + (c+M)2^{-n^2}$ per block and at most $10 Q^2 \delta$ across all blocks.

\item \textbf{Game~8 (Reject copied headers on unopened challenges).} The decryption rule now depends on disclosure. If a query copies the header of an \emph{unopened} challenge ciphertext $\mathrm{ct}_i$, the oracle rejects ($\bot$). If it copies the header of an \emph{already opened} challenge ciphertext $\mathrm{ct}_i$, the oracle performs all checks using the cached resampled witnesses of $\mathrm{ct}_i$ (accepting valid modified ciphertexts with valid MACs under the disclosed key).

In Game~8 we privately flag the first copied-header query on an unopened challenge $i$ that Game~7 would have accepted. Because the exact issued ciphertext is excluded, any accepting query sharing header $H_i$ must either have the same $(Y'_i, C_i)$ with a different tag (impossible since the tag is deterministic given $(u_{\mathrm{mac}}, v'_{\mathrm{mac}})$) or a different authenticated string $(Y', C) \ne (Y'_i, C_i)$ of the same fixed length. Prior to opening index $i$, its authentication key $(u_{\mathrm{mac}}, v'_{\mathrm{mac}})$ is independent of the retained data, messages, payload mask, all other indices' pads and keys, and all public parameters; observing $\tau_i$ fixes $v'_{\mathrm{mac}}$ as a function of $u_{\mathrm{mac}}$ and leaves $u_{\mathrm{mac}}$ uniform. A rejection here reveals nothing about authentication. Game~8 returns $\bot$ regardless of the hidden flag. We can therefore defer sampling $u_{\mathrm{mac}}$ (given $\tau_i$) until index $i$ is opened, without conditioning on earlier failed attempts. By Lemma~\ref{lem:auth}, the chance of a discrepancy at any given query is at most $Q 2^{-n}$. Summing over the at most $Q$ queries gives $\Delta(\text{Game~7}, \text{Game~8}) \le Q^2 2^{-n}$.
\end{enumerate}

This returns us to the example of Huang, Liu, and Qin~\cite{HLQ12}. Once the sender opens a challenge, secrecy of its authentication key is irrelevant: for header $H_i$ the simulator uses the cached disclosed witnesses and makes exactly the Game~7 checks.

\subsection{Ideal simulator implementation}\label{sec:simulator}

The PPT simulator $\mathcal{S}$ generates an endpoint key with known $(\sigma, R_i, S, F)$, salt kernel basis, and certificate tree secrets, runs $\mathcal{A}$'s first phase answering fresh queries with $R_H$-inversion (rejecting $p_H = 0$), and outputs $\mathcal{A}$'s sampler $\mathcal{M}$ unchanged. Given only message lengths $(\ell_1, \dots, \ell_\nu)$, $\mathcal{S}$ runs the bounded dummy algorithm of Section~\ref{sec:all-target} to produce each challenge ciphertext $\mathrm{ct}_i = (H_i, Y'_i, C_i, \tau_i)$ with uniform $C_i$ and independent uniform MAC keys, caching the retained statistics and header data. During the second phase, $\mathcal{S}$ handles fresh headers with $R_H$-inversion (rejecting $p_H = 0$), rejects copied headers of unopened indices, and checks copied headers of opened indices using their cached resampled witnesses.

When an index is opened for the first time, the simulator obtains its message $m_i$ from the ideal oracle. It fills the first $\ell_i$ pad bits by computing $m_i \oplus C_i$, runs the bounded resampler of Section~\ref{sec:all-target} to obtain $(r'_j, z'_j, e'_{0j}, e'_{1j})$ and the complete honest encryption tape, caches the response and witnesses, and returns $(m_i, \omega_i)$ to $\mathcal{A}$. Repeated openings on index $i$ return the cached pair. Finally, $\mathcal{S}$ outputs $\mathcal{A}$'s output.

For every fixed message $m_i$, XOR with $m_i$ is a bijection on the uniform $\ell_i$-bit string $C_i$, and no operation before opening index $i$ depends on its resampled witnesses. Hence the output of $\mathrm{Ideal}$ has the exact distribution of Game~8, and Proposition~\ref{prop:all-target} guarantees exact honest re-encryption for every same-length target message. This proves the single-batch experiment. Adaptive issuance of several batches would require specifying how later samplers depend on the transcript and conditioning each new issuance on the earlier state; it is not part of the theorem.

\subsection{Computational coefficients, signed mixtures, and statistical envelope}\label{sec:accounting}

\begin{table}[t]
\centering
\caption{Computational reduction coefficients in the proof of Theorem~\ref{thm:main-single}. Every test receives one single-secret Decision-LWE input (padded to a common row count) and runs the environment at most once.}\label{tab:loss-breakdown}
\vspace{4pt}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Transition or event & Coefficient & Challenge rows used \\
\midrule
Program all challenge cores (Step~2) & $1$ & $v$ per issued header \\
Reverse programming for public repetitions (Step~3a) & $1$ & $v$ per issued header \\
Different header at issued digest (Step~3a) & $2$ & $2a + 2 + f(n)$ \\
Valid fresh path at new digest (Step~3b) & $2$ & $2a + 4a^2$ \\
Switch the $c$ suffix columns of $L$ (Step~6) & $c$ & $m$ \\
\midrule
Total & $c + 6$ & one vector input per test \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:loss-breakdown} collects the five single-input reductions. Padding every challenge input to a common row count $l_* = \max\{1, v J_*, 2a + 2 + f(n), 2a + 4a^2, m\}$ (where $J_*$ bounds issued headers) and ignoring unused rows is exact on both real and uniform inputs.

\paragraph{Signed mixtures.}
To express the bound in terms of two fixed uniform reductions $\mathcal{B}_+, \mathcal{B}_-$ (one per sign $s \in \{+1, -1\}$ of $\Pr[\mathrm{Real} = 1] - \Pr[\mathrm{Ideal} = 1]$), define a test's signed gap as $\Pr[\text{accept on LWE}] - \Pr[\text{accept on Unif}]$. For $s = +1$, complement the output bits of the core-programming test (Step~2) and the suffix-column test (Step~6) since both transitions move from uniform to LWE; for $s = -1$, leave those two bits uncomplemented. The three event tests (Steps~3a and~3b) stay positive in both orientations, since Step~3 bounds the oracle discrepancy by an event probability regardless of sign and Lemma~\ref{lem:relation} bounds each relation probability by twice its \emph{positive} signed gap plus tails. Selecting one row of Table~\ref{tab:loss-breakdown} with probability proportional to its coefficient using $n^2$ fair bits modulo $c + 6$ introduces rounding error at most $2(c + 6)^2 2^{-n^2}$ after multiplying by $c + 6$, yielding
\begin{equation}\label{eq:signed-mixture}
  s\bigl(\Pr[\mathrm{Real} = 1] - \Pr[\mathrm{Ideal} = 1]\bigr)
  \;\le\; (c + 6)\, g_s + E_{\mathrm{stat}},
\end{equation}
where $g_s$ is the exact signed gap of the finite-coin mixture $\mathcal{B}_s$. (Alternatively, taking $\epsilon$ as the maximum over the five unmixed tests directly avoids the $2(c+6)^2 2^{-n^2}$ rounding term.) Neither version requires nonuniform advice or adversary repetition.

\paragraph{Statistical envelope.}
Since $2^{-a}, q^{-vn}, 2^{-2d}, \delta_0, 2^{-n^2} \le \delta = 2^{-n}$, we can bound the statistical errors in Steps~2--8 by the sum of the following terms:
\begin{itemize}
\item Two header-programming comparisons (Steps~2 and~3a): $16 Q^2 \delta$.
\item Two checked-relation error tails (Step~3): $4 n^{10} \delta_0$, plus fresh-path exception $Q 2^{-a}$.
\item Installing $B_i$ and erasing $R_0$ (Steps~4--5): $(a + 2) g 2^{-2d}$.
\item Suffix-column error cutoff (Step~6): $c m \delta_0$.
\item Endpoint resampling and tape disclosure (Step~7): $10 Q^2 \delta$.
\item Removing the repeated-header stop at both endpoints: $2 Q^2 q^{-vn}$.
\item Unopened copied-header authentication (Step~8): $Q^2 \delta$.
\item Optional signed-mixture rounding: $2(c + 6)^2 2^{-n^2}$.
\end{itemize}
Because $Q \ge n^{12}$ majorizes $a, g, m, c, n^{10}$ and $c + 6 \le n + 6$, this entire sum is strictly bounded by $1024 Q^4 2^{-n}$. For any fixed polynomial environment, $1024 Q^4 2^{-n}$ is negligible in $\lambda$. This completes the proof of Theorem~\ref{thm:main-single}. \qed

\section{Constant Leading Expansion with Advantage Coefficient 3 via Repeated Executions}\label{sec:repeated}

At constant leading expansion ($6209$ at $c = n$), the one-run coefficient grows with the dimension. We can reduce it to $3$ by spending more rows and more time. The reduction receives one long single-secret Decision-LWE input. Two points need care. Its row blocks share a secret, and even on uniform input the base test need not accept half the time. Independent offsets address the first point. A local reference trial, with its output complemented, addresses the second. Neither change affects the scheme or the simulator.

\begin{theorem}[Constant leading expansion with advantage coefficient $3$]\label{thm:repeated}
Let $D_* = c + 6$, $u_* = D_*^2$, $T_* = 2u_* + 1$, and $l_* = \max\{1, v J_*, 2a + 2 + f(n), 2a + 4a^2, m\}$ for a polynomial upper bound $J_*$ on issued headers. For the unchanged scheme and simulator of Sections~\ref{sec:scheme} and~\ref{sec:simulator}, there exist two fixed uniform reductions $\mathcal{B}^\uparrow_+, \mathcal{B}^\uparrow_-$, each receiving a single single-secret Decision-LWE challenge with $T_* l_*$ rows and executing at most $T_*$ independent runs of the environment (or its prefixes), such that
\begin{equation}\label{eq:repeated-bound}
  \bigl|\Pr[\mathrm{Real} = 1] - \Pr[\mathrm{Ideal} = 1]\bigr|
  \;\le\; 3 \max_{\pm} \Adv_{\mathrm{LWE}}(\mathcal{B}^\uparrow_\pm)
          + 1024\, Q^4 2^{-n},
\end{equation}
where $Q$ is the per-execution cost envelope of Theorem~\ref{thm:main-single}. At $c = n$, the scheme has leading ciphertext expansion coefficient $6209$, advantage coefficient $3$, and at most $2(n+6)^2 + 1$ environment executions per reduction.
\end{theorem}

\begin{proof}
Let $g_+, g_-$ be the exact signed LWE-minus-uniform gaps of the two finite-coin base mixtures $\mathcal{B}_+, \mathcal{B}_-$ from~\eqref{eq:signed-mixture} on $l_*$-row inputs, so that for each sign $s \in \{+1, -1\}$,
\[
  s\bigl(\Pr[\mathrm{Real} = 1] - \Pr[\mathrm{Ideal} = 1]\bigr)
  \;\le\; \min\bigl(D_* g_s + 1024 Q^4 2^{-n},\; 1\bigr).
\]
The gap here is that of the actual binary-output algorithm $\mathcal{B}_s$. We need not estimate its unknown baseline acceptance probability, and no statistical approximation error is multiplied by $T_*$.

\paragraph{Independent-instance splitting (Han--Yi--Liu--Gu transform).}
Given one $(T_* l_*)$-row Decision-LWE input $(A, b)$, partition it into $T_*$ disjoint $l_*$-row blocks $(A_1, b_1), \dots, (A_{T_*}, b_{T_*})$, draw independent uniform offsets $t_1, \dots, t_{T_*} \gets \Rring^n$, and form
\[
  (A_i,\, b_i + A_i t_i) \qquad (1 \le i \le T_*).
\]
Splitting the rows and shifting the secrets in this way is due to Han, Yi, Liu, and Gu~\cite[Theorem~13, Eq.~(27), pp.~81--82]{HYLG25}. On a uniform input, the resulting $T_*$ pairs are independent and uniform. For a real LWE input $(A, A s_0 + e)$, fix the original secret $s_0$. The independent offsets make the sums $s_0 + t_i$ independently uniform on $\Rring^n$ and independent of all $(A_i, e_i)$, so the joint law does not depend on $s_0$. Thus the $T_*$ trials are independent even unconditionally. They use separate public matrices $A_i$; the transform does not manufacture multiple independent secret columns sharing one matrix $A$.

\paragraph{Balanced-reference majority amplification.}
The splitting step of~\cite{HYLG25} gives independent inputs. To amplify the signed gap $g_s$ without knowing or estimating $\mathcal{B}_s$'s baseline acceptance probability, we balance each trial against a local reference. For sign $s$, in each trial $i = 1, \dots, T_*$, flip a fresh fair coin $c_i \gets \{0, 1\}$:
\begin{itemize}
\item If $c_i = 0$, run $\mathcal{B}_s$ (with fresh randomness and a fresh environment execution) on the processed block $(A_i, b_i + A_i t_i)$ and record its output bit $X_i$.
\item If $c_i = 1$, generate a local independent uniform $l_*$-row input $(U_i, u_i)$, run $\mathcal{B}_s$ on $(U_i, u_i)$, and record the \emph{complemented} bit $X_i = 1 - \mathcal{B}_s(U_i, u_i)$.
\end{itemize}
Let $q_0 = \Pr[\mathcal{B}_s(\mathrm{Unif}) = 1]$ and $p_0 = \Pr[\mathcal{B}_s(\mathrm{LWE}) = 1] = q_0 + g_s$. Then $X_1, \dots, X_{T_*}$ are independent Bernoulli random variables with common mean
\[
  \E[X_i \mid \mathrm{Unif}] = \frac{q_0 + (1 - q_0)}{2} = \frac{1}{2},
  \qquad
  \E[X_i \mid \mathrm{LWE}] = \frac{p_0 + (1 - q_0)}{2} = \frac{1 + g_s}{2}.
\]
The reduction $\mathcal{B}^\uparrow_s$ returns the majority bit of $(X_1, \dots, X_{T_*})$.

For $u \ge 1$, let $M_u(p) = \sum_{j=u+1}^{2u+1} \binom{2u+1}{j} p^j (1 - p)^{2u+1-j}$ be the probability that $2u+1$ independent $\mathrm{Bernoulli}(p)$ trials have majority $1$. Differentiating term-by-term and applying $j\binom{2u+1}{j} = (2u+1)\binom{2u}{j-1}$ and $(2u+1-j)\binom{2u+1}{j} = (2u+1)\binom{2u}{j}$ telescopes all interior terms, giving
\[
  M_u'(p) = (2u + 1)\binom{2u}{u} p^u (1 - p)^u.
\]
By symmetry, $M_u(1/2) = 1/2$ and $M_u(1 - p) = 1 - M_u(p)$. Moreover, $\binom{2u}{u} / 4^u \ge 1/(2\sqrt{u})$ holds at $u = 1$ ($1/2 \ge 1/2$) and inductively for all $u \ge 1$ because $\bigl(\frac{2u+1}{2u+2}\bigr)^2 = \frac{4u^2 + 4u + 1}{4u^2 + 8u + 4} > \frac{u}{u+1}$. Setting $u = u_* = D_*^2$, for every $0 \le x \le 1/D_*$ we have
\[
  M_{u_*}\!\Bigl(\frac{1 + x}{2}\Bigr)' = \frac{1}{2} M'_{u_*}\!\Bigl(\frac{1 + x}{2}\Bigr)
  \;\ge\; \frac{2u_* + 1}{4\sqrt{u_*}}(1 - x^2)^{u_*}
  \;\ge\; \frac{D_*}{2}(1 - u_* x^2),
\]
using $(1 - x^2)^{u_*} \ge 1 - u_* x^2$ by Bernoulli's inequality. Setting $z = \min(|g_s|, 1/D_*)$, monotonicity, symmetry, and integrating over $[0, z]$ yield
\[
  \Adv_{\mathrm{LWE}}(\mathcal{B}^\uparrow_s)
  = \Bigl|M_{u_*}\!\Bigl(\frac{1 + g_s}{2}\Bigr) - \frac{1}{2}\Bigr|
  \;\ge\; \frac{D_*}{2}\Bigl(z - \frac{u_* z^3}{3}\Bigr)
  \;\ge\; \frac{D_*}{2}\Bigl(z - \frac{z}{3}\Bigr)
  = \frac{1}{3}\min(D_* |g_s|,\, 1).
\]
If $D_* g_s \le 1$, then $s(\Pr[\mathrm{Real} = 1] - \Pr[\mathrm{Ideal} = 1]) \le \max(0, D_* g_s) + 1024 Q^4 2^{-n} \le 3 \Adv_{\mathrm{LWE}}(\mathcal{B}^\uparrow_s) + 1024 Q^4 2^{-n}$; if $D_* g_s > 1$, then $\Adv_{\mathrm{LWE}}(\mathcal{B}^\uparrow_s) \ge 1/3$ and $3 \Adv_{\mathrm{LWE}}(\mathcal{B}^\uparrow_s) \ge 1$ trivially dominates the left-hand side. Taking the sign $s$ matching $\Pr[\mathrm{Real} = 1] - \Pr[\mathrm{Ideal} = 1]$ proves~\eqref{eq:repeated-bound}.
\end{proof}

\paragraph{Wrapper overhead and intermediate tradeoff.}
Outside the $T_*$ base runs, the wrapper uses $T_* n l_*$ ring multiplications, at most $T_* n l_*$ ring additions, at most $T_*[(n+1)l_* + n]k$ random bits for offsets and reference inputs, $T_*$ coin flips, and a majority count. Choosing any integer $1 \le h_* \le D_*$ and setting $u_* = h_*^2$ replaces the coefficient $3$ in~\eqref{eq:repeated-bound} by $3 D_* / h_*$ using $2h_*^2 + 1$ runs (since $\min(D_* |g_s|, 1) \le (D_*/h_*)\min(h_* |g_s|, 1)$); for instance, $c = n$ and $h_* = \lceil \sqrt{n} \rceil$ gives constant leading expansion $6209$ and advantage coefficient $O(\sqrt{n})$ in $O(n)$ executions. At $c = n$ and the minimum $n = 2^{16}$, $T_* = 2(n+6)^2 + 1 = 8{,}591{,}507{,}529$, so Theorem~\ref{thm:repeated} bounds advantage loss rather than running-time loss.

\section{Companions: Rerandomization, \texorpdfstring{T\kern.06em r}{Tr}apdoor Extension, and Direct CPA}\label{sec:rerand-extension}

The shared base raises a question independent of the CCA2 proof: which changes to a matrix preserve the law of a single-secret input? Throughout this section, $A \in \Rring^{n \times l}$ and ordinary single-secret LWE supplies one row $b = s^T A + e^T \in \Rring^{1 \times l}$. (By contrast, a rank-one array $a s^T + E$ for a public column $a$ has sparse design rows $a_i e_j^T$ with repeated coefficients, which does not match the uniform independent matrix assumption.)

\subsection{Binary-product rerandomization and shared error covariance}\label{sec:rerand}

\begin{proposition}[Binary-product leftover hash and error correlation]\label{prop:binary-lhl}
Let $A \gets \Rring^{n \times l}$, $b \gets \Rring^{1 \times l}$, and $R \gets \{0, 1\}^{l \times d}$, and set $(B, c) = (AR, bR)$. Then for independent uniform $(U_1, U_2)$ of the same shapes and $t = n + 1$,
\begin{equation}\label{eq:binary-lhl}
  \Delta\bigl((A, b, B, c),\; (A, b, U_1, U_2)\bigr)
  \;\le\; \frac{d}{2}\sqrt{\frac{q^t}{2^l}},
\end{equation}
and the corresponding bound for $(A, AR)$ uses $t = n$. For $l \ge tk + 2\lambda$, the right-hand side is at most $d 2^{-\lambda - 1}$.
\end{proposition}

\begin{proof}
Any two distinct binary columns in $\{0, 1\}^l$ differ by a vector in $\{-1, 0, 1\}^l$ containing at least one unit entry $\pm 1$. For a uniform $t$-row matrix $[A; b] \in \Rring^{t \times l}$, the collision probability on that difference is exactly $q^{-t}$. Hence the mean conditional collision probability of one product column is $2^{-l} + (1 - 2^{-l}) q^{-t}$. Applying Cauchy--Schwarz as in Lemma~\ref{lem:short-products} and summing over $d$ columns averaged over $(A, b)$ yields~\eqref{eq:binary-lhl}.
\end{proof}

Note two critical limitations of~\eqref{eq:binary-lhl}. First, it does \emph{not} retain $R$ publicly: disclosing $R$ makes $(B, c) = (AR, bR)$ hold with certainty. Second, on the LWE side ($c = s^T B + e^T R$), the output errors share the same initial vector $e$: conditioned on $e$, each entry of $e^T R$ has mean $\frac{1}{2}\sum_i e_i$, and given $R$, two output errors have covariance $\Var(e_1)\sum_i R_{ij} R_{ij'}$ before modular reduction (identical columns of $R$ force identical output errors).

\subsection{Sharp integer-box support criterion}\label{sec:support}

For a fixed pair $(A, b) \in \Rring^{n \times l} \times \Rring^{1 \times l}$, let $\Lambda = \{x \in \Z^l : Ax = 0 \pmod{q}\}$ with integral basis $K$, and define
\[
  \rho(t) = \min\bigl\{\|x\|_\infty : x \in \Lambda,\; b x = t \pmod{q}\bigr\}
\]
(with $\min \emptyset = +\infty$). Unrestricted differences in $\Lambda$ reach precisely the multiples of $\gcd(q, (bK)_1, \dots, (bK)_l)$. Here and below $R_*,E_*\in\Z_{\ge0}$ are integral radii and the minimization over $\delta$ is over integers.

\begin{proposition}[Necessary and sufficient common-ciphertext box test]\label{prop:support-criterion}
For Regev ciphertexts $(Ar,\, br + \mu q/2 + e_v)$ with integer-box supports $\|r\|_\infty \le R_*$ and $|e_v| \le E_*$, there exists a common ciphertext simultaneously explainable for both $\mu = 0$ and $\mu = 1$ if and only if
\begin{equation}\label{eq:support-criterion}
  \min_{|\delta| \le 2 E_*} \rho(q/2 + \delta) \;\le\; 2 R_*.
\end{equation}
\end{proposition}

\begin{proof}
Subtracting two valid explanations for $\mu = 0$ and $\mu = 1$ yielding the same ciphertext immediately gives $x = r_0 - r_1 \in \Lambda$ with $\|x\|_\infty \le 2 R_*$ and $b x = q/2 + (e_{v,1} - e_{v,0}) \pmod{q}$, proving necessity. Conversely, given $x \in \Lambda$ with $\|x\|_\infty \le 2R_*$ and $|\delta| \le 2E_*$ realizing~\eqref{eq:support-criterion}, split each coordinate as $r_{0,i} = \lceil x_i / 2 \rceil \in [-R_*, R_*]$ and $r_{1,i} = -\lfloor x_i / 2 \rfloor \in [-R_*, R_*]$ (and split $\delta$ analogously into $e_{v,0}, e_{v,1} \in [-E_*, E_*]$), yielding identical ciphertexts for $\mu = 0$ and $\mu = 1$.
\end{proof}

When $b = s^T A + e^T$ with $|e_i| \le D$, every difference $x \in \Lambda$ with $\|x\|_\infty \le 2R_*$ satisfies $|bx \bmod q| \le 2 l D R_*$, so the decryption margin $2l D R_* + 2 E_* < q/2$ precludes even one common ciphertext. Even full modular rank does not guarantee shortness: at $q = 16$, $A = (1, 0)$, $b = (0, 1)$, we have $\rho(8) = 8$, so~\eqref{eq:support-criterion} fails at $R_* = 3, E_* = 0$ and attains equality at $R_* = 4$. Likewise, attempting to extend a challenger pair $(A, b)$ via $A' = [A \mid A R_0 + G_n^T]$ and $b' = [b \mid b R_0]$ fails on the real LWE side because
\[
  b' - s^T A' = [e^T \mid e^T R_0 - s^T G_n^T],
\]
where the uncancelled term $-s^T G_n^T$ reaches $q/n$ even for a unit secret coordinate and $q/2$ for a vector with one coordinate equal to $n/2$ and all others zero, regardless of the error bound.

\subsection{Positive independent-row trapdoor extension at polynomial modulus}\label{sec:row-extension}

For polynomial $q$, an independent uniform row $b$ \emph{can} be added to a sheared kernel trapdoor of $A$ constructively.

\begin{theorem}[Independent-row trapdoor extension]\label{thm:row-extension}
Let $A = [A_0 \mid G_n^T - A_0 R] \in \Rring^{n \times l}$ with $l = f(n)$ be generated with its sheared kernel basis $K$ by Lemma~\ref{lem:salt-basis}, and let $b \gets \Rring^{1 \times l}$ be an independent uniform row. Given $(A, K, b)$ alone, there is a deterministic polynomial-time algorithm using $O(256 q l)$ elementary subset-sum table updates that, except with probability at most $256 \cdot 2^{-2n}$, outputs an integral basis $K_{\mathrm{ext}} = K T C$ for the joint integer kernel $\Lambda_q^\perp([A; b])$ together with a joint syndrome preimage solver, satisfying
\[
  \|K_{\mathrm{ext}}\| < n^{15} \qquad\text{and}\qquad \|K_{\mathrm{ext}}^{-1}\| < n^{15}.
\]
In particular, $K_{\mathrm{ext}}$ meets all hypotheses of the finite rational-metric sampler (Lemma~\ref{lem:lattice-sampling}) for $J = I_l / X^2$.
\end{theorem}

\begin{proof}
Write the invertible shear matrix as $S_R = \bigl(\begin{smallmatrix} I & R \\ 0 & I \end{smallmatrix}\bigr)$, so $b S_R$ is uniform on $\Rring^{1 \times l}$. On the $h(n) = 264n$ leading-unit basis columns of $K$ (which have the form $\Psi(e_i, D((-A_0 e_i)^T)^T)$), the entries of $bK$ equal the independent leading entries of $b S_R$ shifted by fixed functions of the gadget portion of $b S_R$; hence these $h(n)$ values of $bK$ are independent uniform \emph{conditional on the gadget portion of $b S_R$}. Because $k \le n$ and $h(n) = 264n$, we may reserve $w = 256$ leading-unit columns of $K$ as \emph{pivots} and $k + 4n$ disjoint leading-unit columns as a \emph{reservoir}.

For each pivot $j \in \{0, \dots, w-1\}$, we seek a binary vector over the reservoir whose inner product with the reservoir's $bK$-values equals $n^j - (bK)_{\mathrm{pivot}\, j} \pmod{q}$. For a fixed pivot, this target is uniform and independent of the reservoir. By Proposition~\ref{prop:binary-lhl} (with $t = d = 1$ and length $k + 4n$), the binary subset-sum image misses a uniform target with probability at most $\frac{1}{2}\sqrt{q / 2^{k + 4n}} = 2^{-2n - 1}$. Union-bounding over all $w = 256$ pivots gives failure probability at most $256 \cdot 2^{-2n - 1} < 256 \cdot 2^{-2n}$.

Because $q = n^{256}$ is polynomial, dynamic programming finds the binary coefficients deterministically in $O(q (k + 4n))$ table updates per pivot: maintain a table of reachable residues initialized to $\{0\}$; for each reservoir value $v_i$, insert $r + v_i \pmod{q}$ for every $r$ reachable in the preceding table layer, storing a predecessor and one bit for newly reached residues; backtracking recovers the exact binary mask. Adding the selected reservoir columns to each pivot column and permuting the $w$ pivots to the end defines a unimodular transformation $T$ with $\|T\|, \|T^{-1}\| \le 1 + l$ satisfying $b K T = [a_0 \mid G_1^T]$.

Let $C$ be the unsheared kernel basis of Lemma~\ref{lem:salt-basis} for the single row $[a_0 \mid G_1^T]$. Because $K$ generates $\Lambda_q^\perp(A)$ and $T$ is unimodular, $K_{\mathrm{ext}} = K T C$ is a full integral basis of $\Lambda_q^\perp([A; b])$. For a joint syndrome $(u,v)$, the first lift needs only $A$. Its invertible column shear exposes $G_n^T$, which contains unit columns, so $A$ has full row rank modulo $2$. Binary elimination selects $n$ columns with odd determinant. Solve on that minor modulo $q$ (its determinant is a unit) and put zeros elsewhere to obtain $Ax_0=u$. Add the last $w$ columns of $KT$ weighted by the base-$n$ digits of $v-bx_0\bmod q$. This corrects the last syndrome and leaves $Ax_0$ unchanged.

For the norm bounds, each unsheared basis (before shearing in $K$, and $C$) is a permutation of a block triangular matrix with an identity block, a digit block of norm at most $ln$, and a gadget block $nI - \mathrm{shift}$ whose inverse has norm at most $1/(n-1)$; block substitution bounds both norm and inverse norm by $2 + ln + n + ln/(n-1) < n^4$. Both $S_R$ and $S_R^{-1}$ have norm at most $1 + ln < n^4$, and $1 + l < n^3$. Hence $\|K_{\mathrm{ext}}\|, \|K_{\mathrm{ext}}^{-1}\| < n^4 \cdot n^4 \cdot n^3 \cdot n^4 = n^{15}$. Consequently every Gram--Schmidt vector of $K_{\mathrm{ext}}$ has Euclidean length at least $n^{-15}$, satisfying $n^{15}/X < 1/n$ and $X n^{15} < W$ for $J = I_l / X^2$.
\end{proof}

\subsection{Direct single-secret CPA scheme and the role of the shared base}\label{sec:direct-cpa}

Here $\epsilon=\epsilon_{\mathrm{CPA}}$ is the advantage of the $l$-row test in the following proof, not the maximum in Theorem~\ref{thm:main-single}. The total bits term is a deterministic polynomial upper bound on all message bits encrypted in the challenge batch. Cache each full answer on first opening. This CPA experiment has no decryption oracle and does not use the independent-row extension.

\begin{proposition}[Direct single-secret SIM-SO-CPA construction]\label{prop:direct-cpa}
Let $l = f(n+1)$. Consider the public-key encryption scheme whose public key is $(A, b)$ with $A \gets \Rring^{n \times l}$ and $b = s^T A + e^T$ (bounded width-$n$ errors), encrypting each bit $\mu_j \in \{0, 1\}$ with an independent honest width-$X$ vector $r_j \in \Z^l$ as $(A r_j,\, b r_j + \mu_j q/2) \pmod{q}$. Decryption subtracts $s^T A r_j$ and rounds to the nearest multiple of $q/2$. Then decryption is perfectly correct, and the scheme achieves sender-adaptive SIM-SO-CPA security with single-execution distinguishing-advantage loss $1$:
\[
  \bigl|\Pr[\mathrm{Real}_{\mathrm{CPA}} = 1] - \Pr[\mathrm{Ideal}_{\mathrm{CPA}} = 1]\bigr|
  \;\le\; \epsilon + l\delta_0 + g(n+1) 2^{-2(n+1)} + (\text{total bits})(3l + 2)\delta_0.
\]
\end{proposition}

\begin{proof}
Because $\|r_j\|_{\max} \le n^{86}$ and $\|e\|_{\max} \le n^2$, the decryption noise satisfies $|e^T r_j| \le l n^{86} n^2 < q/4$, giving perfect correctness. In the security proof, use one $l$-row single-secret Decision-LWE challenge to switch $(A, b)$ to uniform (cost $\epsilon + l\delta_0$); throughout this transition, all openings still use the genuine initial tapes, requiring no trapdoor for the challenge matrix. \emph{After} switching $(A, b)$ to uniform, replace the stacked $(n+1) \times l$ matrix $[A; b]$ by the kernel-basis distribution of Lemma~\ref{lem:salt-basis} at $t = n+1$ (cost $g(n+1) 2^{-2(n+1)}$). Sample challenge ciphertexts $(u_j, v_j)$ independently uniformly from lengths alone, and upon opening bit $\mu_j$ resample $r_j$ via Lemma~\ref{lem:lattice-sampling} at syndrome $(u_j, v_j - \mu_j q/2)$ together with honest interval tapes. By the translate-mass argument of Lemma~\ref{lem:lattice-sampling}, each bit incurs at most $[l + 1 + (l + 1) + l]\delta_0 = (3l + 2)\delta_0$ statistical error.
\end{proof}

Notice why this direct CPA scheme does not extend trivially to CCA2: appending an unverified public tag leaves decryption invariant when the tag is modified, whereas a CCA2 simulator must consistently reject fresh invalid ciphertexts and answer fresh valid decryption queries across the key switch without ever holding a trapdoor for the challenge matrix. The shared-base architecture of Sections~\ref{sec:certificates}\kern.12em--\kern.12em\ref{sec:scheme} provides precisely that consistency mechanism using the opposite orientation of the LWE samples.

\section{Structural Packing Lower Bound and Repetition Boundaries}\label{sec:packing}

\subsection{Simultaneous-coding packing theorem for response-based encoders}\label{sec:packing-thm}

Why does a narrower response cost more ciphertext bits? For the response-based encoders below, several letters must fit simultaneously in the transmitted group. This counting argument avoids likelihood ratios at rare atoms and still applies when the sample count $l$ exceeds the output dimension by any polynomial factor.

Let $q$ be a power of two, $A \gets \Rring^{l \times n}$, $1 \le c \le n$, $r = \lfloor n/c \rfloor$, and $h = r + 1$. In the \emph{uniform experiment}, $V \gets \Rring^{l \times c}$ is independent of $A$. In the \emph{structured experiment}, $V = A S + F \pmod{q}$ for independent uniform $S \gets \Rring^{n \times c}$ and independent error $F \in \Rring^{l \times c}$ with any fixed distribution. (One secret corresponds to $c = 1$; $l$ may be arbitrarily large.) Fix a finite alphabet $\mathcal{Z}$ of size $D \ge 2$ and a finite abelian group $\mathcal{G}$ for the transmitted component. Allow all objects below to depend on common randomness $\omega$ independent of $(A, V, S, F)$, with $\mathcal{G}$ and $\mathcal{Z}$ fixed:
\begin{enumerate}
\item There is an arbitrary (possibly nonlinear, inefficient) map $\phi_V : \mathcal{Z} \to \mathcal{G}$ depending on $(V, \omega)$ \emph{with no other dependence on $A$}, and a subgroup $H_A \le \mathcal{G}$ depending on $(A, \omega)$ (representing the image of a sender variable) common to all responses at design $A$. (Any fixed shift depending on $(A, V)$ can be absorbed by translation.)
\item There are subsets $E_0, E_1 \subseteq \mathcal{G}$ with $0 \in E_0$ and $-(E_0 + \dots + E_0) \subseteq E_1$ ($r$-fold Minkowski sum). In the uniform experiment, with probability at least $1 - \delta_I$, the sets $\phi_V(z) + H_A + E_1$ are pairwise disjoint across distinct $z \in \mathcal{Z}$.
\item In the structured experiment, define the opening deficit
\[
  d(A, V, \omega) = 1 - \frac{1}{D} \max_{y \in \mathcal{G}} \bigl|\{z \in \mathcal{Z} : y \in \phi_V(z) + H_A + E_0\}\bigr|,
\]
and suppose $\E[d(A, V, \omega)] \le \eta$.
\end{enumerate}

\begin{theorem}[Simultaneous-coding packing lower bound]\label{thm:packing}
Under hypotheses 1--3 above, set $\gamma = 1 - \prod_{j=0}^{c-1}(1 - 2^{j-n}) \le (2^c - 1) 2^{-n}$. Then
\begin{equation}\label{eq:packing-bound}
  \log_2|\mathcal{G}|
  \;\ge\; h\,\max\bigl\{0,\; 1 - \delta_I - 2r(\eta + \gamma)\bigr\}\log_2 D.
\end{equation}
Moreover, $\eta + \gamma$ in~\eqref{eq:packing-bound} may be replaced by $\min\bigl(1,\, \eta / (1 - \gamma)\bigr)$.
\end{theorem}

\begin{proof}
We encode several letters at once using $h = r + 1$ independent uniform blocks $V_1, \dots, V_h \gets \Rring^{l \times c}$ and one common $\omega$. For each $i \in \{1, \dots, h\}$, we couple a design matrix $A_i$ so that $(A_i, V_i)$ has the exact uniform-experiment law while every cross pair $(A_i, V_j)$ ($j \ne i$) is distributed close to the structured-experiment law (there is no requirement that $A_i = A_{i'}$).

Fix $i$. Arrange the remaining $r$ blocks $(V_j)_{j \ne i}$ side by side, subtract independent fresh errors $F_{ij}$ of the stipulated error law from each, and pad the resulting $l \times rc$ matrix on the right with $n - rc$ independent uniform columns to obtain $B_i \in \Rring^{l \times n}$. Draw an independent uniform invertible matrix $T_i \in \mathrm{GL}_n(\Rring)$ and set $A_i = B_i T_i^{-1} \pmod{q}$. (Because $q$ is a power of two, a matrix over $\Rring$ is invertible if and only if its determinant is odd, i.e., it is invertible modulo $2$.) Conditioned on $T_i$ and the newly drawn errors $(F_{ij})_{j \ne i}$, $B_i$ is uniform and independent of $V_i$, hence $A_i$ is uniform and independent of $(V_i, T_i, (F_{ij})_{j \ne i})$.

For every $j \ne i$, denoting by $T_{ij} \in \Rring^{n \times c}$ the $c$-column block of $T_i$ aligned with $V_j$, we have
\[
  V_j = A_i T_{ij} + F_{ij} \pmod{q}.
\]
The marginal distribution of $T_{ij}$ is uniform on $n \times c$ matrices over $\Rring$ conditioned on having linearly independent columns modulo $2$: any independent binary prefix of $c$ columns extends to an invertible matrix modulo $2$ in exactly $\prod_{j=c}^{n-1}(2^n - 2^j)$ ways with all higher-bit lifts free, and column permutation covers every block position. For unconditioned uniform $S \gets \Rring^{n \times c}$, failing column independence modulo $2$ occurs with exact probability $\gamma = 1 - \prod_{j=0}^{c-1}(1 - 2^{j-n}) \le (2^c - 1) 2^{-n}$. Conditioning on an event of probability $1 - \gamma$ shifts total variation distance by $\gamma$, and by nonnegativity of $d \in [0, 1]$ it inflates expectation by at most a factor $1/(1 - \gamma)$. Hence, for every cross pair $i \ne j$,
\[
  \E\bigl[d(A_i, V_j, \omega)\bigr] \;\le\; \min\Bigl(\eta + \gamma,\; \frac{\eta}{1 - \gamma},\; 1\Bigr).
\]
These are marginal bounds and require no independence across distinct pairs.

Now fix a realization of $(V_1, \dots, V_h, \omega)$ and $(A_1, \dots, A_h)$. For each ordered pair $i \ne j$, pick $y_{ij} \in \mathcal{G}$ attaining the maximum in $d(A_i, V_j, \omega)$ and let $Z_{ij} = \{z \in \mathcal{Z} : y_{ij} \in \phi_{V_j}(z) + H_{A_i} + E_0\}$. For each $j \in \{1, \dots, h\}$, set $Z'_j = \bigcap_{i \ne j} Z_{ij}$. Call index $i$ \emph{good} if the uniform separation condition holds for $(A_i, V_i)$. Let $J = \{j \in \{1, \dots, h\} : |Z'_j| > D/2\}$ discard all coordinates with small or empty intersections.

For every tuple $(z_j)_{j \in J} \in \prod_{j \in J} Z'_j$, form the single simultaneous code symbol
\[
  Y = \sum_{j \in J} \phi_{V_j}(z_j) \in \mathcal{G}.
\]
Fix arbitrary choices of $z_j \in Z'_j$ for all bad indices $j \in J$. Then the remaining good coordinates $(z_i)_{i \in J,\, i\text{ good}}$ are uniquely recoverable from $Y$: for any good $i \in J$, subtract $\sum_{j \in J \setminus \{i\}} y_{ij}$ from $Y$; by feasibility ($z_j \in Z_{ij}$), each term $\phi_{V_j}(z_j) - y_{ij}$ lies in $H_{A_i} - E_0$, so the sum over the at most $r$ indices $j \in J \setminus \{i\}$ lies in $H_{A_i} + E_1$ (using $0 \in E_0$ and $-(E_0 + \dots + E_0) \subseteq E_1$). Thus $Y - \sum_{j \in J \setminus \{i\}} y_{ij} \in \phi_{V_i}(z_i) + H_{A_i} + E_1$, which uniquely determines $z_i$ by separation at the good index $i$. Because all designs and offsets are fixed across this code,
\[
  \log_2|\mathcal{G}| \;\ge\; \sum_{i \in J,\; i\text{ good}} \log_2 |Z'_i|.
\]
Writing $e_i = 1 - |Z'_i| / D$, union-bounding over $j \ne i$ gives $e_i \le \sum_{j \ne i} d(A_j, V_i, \omega)$. Whenever $e_i < 1/2$ (i.e., $i \in J$), concavity of $\log_2(1 - x)$ on $[0, 1/2]$ yields $\log_2(1 - e_i) \ge -2 e_i$, and since $\log_2 D \ge 1$ we obtain
\[
  \log_2 |Z'_i| = \log_2 D + \log_2(1 - e_i) \;\ge\; (1 - 2e_i)\log_2 D.
\]
For any omitted good index ($e_i \ge 1/2$), $(1 - 2e_i)\log_2 D \le 0$, while a bad index contributes $0$. Therefore,
\[
  \log_2|\mathcal{G}| \;\ge\; \sum_{i=1}^h \bigl(1 - \mathbf{1}_{i\text{ bad}} - 2 e_i\bigr) \log_2 D.
\]
Taking expectations and substituting $\Pr[i\text{ bad}] \le \delta_I$ and $\E[e_i] \le r \cdot \min(\eta + \gamma, \eta/(1-\gamma), 1)$ establishes~\eqref{eq:packing-bound}.
\end{proof}

\subsection{Asymptotic sharpness, application to the construction, and scope boundaries}\label{sec:packing-app}

\begin{proposition}[Sharpness and application to Section~\ref{sec:scheme}]\label{prop:packing-app}
\begin{enumerate}
\item At $c = 1$, the leading factor $h = n + 1$ in~\eqref{eq:packing-bound} is asymptotically sharp: taking zero error, $E_0 = E_1 = \{0\}$, $\mathcal{Z} = \Rring$, $\mathcal{G} = \Rring^l$, $H_A = \im(A)$, $\phi_v(z) = vz$, and $l = n + 1 + \lceil (\log_2 n)^2 \rceil$ gives $\eta = 0$ and $\delta_I < 2^{n+1-l}$, so $\log_2|\mathcal{G}| / \log_2 D = l$ approaches $n + 1$.
\item Applied to a single first-component block of the encryption scheme of Section~\ref{sec:scheme} ($\mathcal{G} = \Rring^m$, $H_U = \im(U)$, $\mathcal{Z} = [0, \beta)^c$, $\phi_V(z) = Vz$), Theorem~\ref{thm:packing} forces
\[
  \frac{\log_2|\mathcal{G}|}{\log_2 D}
  \;\ge\; \Bigl(\Bigl\lfloor \frac{n}{c} \Bigr\rfloor + 1\Bigr)\bigl(1 - g 2^{-2d}\bigr)
  = \Omega\Bigl(1 + \frac{n}{c}\Bigr),
\]
matching the leading expansion order of Proposition~\ref{prop:correctness-sizes} across all $1 \le c \le n$.
\end{enumerate}
\end{proposition}

\begin{proof}
For part~1, exposing the columns of $[A \mid v] \in \Rring^{l \times (n+1)}$ in order shows column linear independence modulo $2$ holds except with probability at most $\sum_{j=0}^n 2^{j - l} < 2^{n + 1 - l}$; an odd $(n+1)\times(n+1)$ minor supplies a left inverse over $\Rring$, giving separation, while structured $v = As$ puts every $vz \in \im(A)$ ($\eta = 0$). (This is a combinatorial sharpness witness with no zero-noise computational claim.) The approach is relative: $l/(n+1)\to1$ whereas $l-(n+1)=\lceil(\log_2 n)^2\rceil$ grows.

For part~2, use canonical low representatives $z \in [0, \beta)^c$ in the honest support. On the structured side ($V = US + F$ with $|F_{ij}| \le n^2$), taking $y = 0$, sender variable $r = -Sz \pmod{q}$, and error $e_0 = -Fz$ shows that every $z \in \mathcal{Z}$ is feasible with $\eta = 0$ inside the $\ell_\infty$-box $E_0$ of radius $c n^2 \beta$. Even $r = \lfloor n/c \rfloor$ copies of $E_0$ have sum contained in the box $E_1$ of radius $r c n^2 \beta \le n^{67} < n^{134}$, which fits inside the honest error acceptance box. At uniform $(U, V)$, separation holds except with probability $\delta_I \le g 2^{-2d}$ by closeness to the honest trapdoor inversion distribution. Since $\eta = 0$, the conditional form $\eta / (1 - \gamma) = 0$ applies for every $1 \le c \le n$ (including $c = n$), yielding the stated bound.
\end{proof}

\paragraph{Scope boundaries.}
Theorem~\ref{thm:packing} accommodates responses reshaped into multiple columns, deterministic or commonly randomized subset sums, and arbitrary nonlinear $\phi_V$ satisfying the separation and common-subgroup hypotheses, without fixing a sample budget or hybrid structure. It does \emph{not}, however, establish a universal black-box ciphertext lower bound: it excludes encoders whose letter-dependent map depends essentially on \emph{both} $A$ and $V$, schemes with a response-dependent nuisance subgroup, and decryption using external side information. To see why the common subgroup matters, take two distinct nonzero binary vectors $v, w$ with variable subgroups $H_v = \langle w \rangle$ and $H_w = \langle v \rangle$: a shift in $H_v$ need not be absorbable in $H_w$, breaking the cross-term cancellation.

\subsection{Short-header equivocation limit}\label{sec:short-header}

\begin{proposition}[Short-header counting bound]\label{prop:short-header}
Fix a simulated public key and transmitted ciphertext. Suppose every valid sender opening supplies a header witness $x$ from a set of size at most $2^b$ that, together with the transmitted ciphertext, determines the plaintext uniquely (for instance, seeding a deterministic stream generator XORed with a ciphertext body). Then at most $2^b$ distinct messages admit openings, so opening succeeds for an independent uniform $\ell$-bit target with probability at most $\min(1, 2^{b - \ell})$. In our construction, deriving a longer pad deterministically from $t$ blocks yields $b = t c p$, so preserving all-target opening requires $t c p \ge \ell$.
\end{proposition}

\begin{proof}
Two messages cannot share a header witness. Choosing one opening per reachable message thus gives distinct witnesses $x$, so the number of messages is at most $2^b$. The bound is attained by using $x$ directly as the first $\min(b, \ell)$ bits of a one-time pad with zero remaining bits.
\end{proof}

\subsection{Quadratic trial lower bound for independent binary outputs}\label{sec:binary-trials}

Theorem~\ref{thm:repeated} achieves advantage coefficient $3$ from $T_* = 2 D_*^2 + 1$ independent trials. For reductions that process only independent binary trial outputs, this quadratic trial count is tight in order.

\begin{proposition}[Independent binary trial ceiling]\label{prop:binary-trials}
Consider $t$ independent bits of mean $1/2$ under $P_0$ and mean $(1 + x)/2$ under $P_x$ ($|x| \le 1$). Any randomized post-processing of the $t$ bits changes its acceptance probability by at most $\frac{1}{2}\sqrt{(1 + x^2)^t - 1}$. In particular, if $t x^2 \le 1/2$, achieving distinguishing gap at least $D_* |x| / 3$ for arbitrarily small nonzero $x$ requires $t \ge 2 D_*^2 / 9$.
\end{proposition}

\begin{proof}
Write $\epsilon_i \in \{-1, +1\}$ for the centered $i$-th bit. By independence, the likelihood ratio is $L = dP_x / dP_0 = \prod_{i=1}^t (1 + x \epsilon_i)$, satisfying $\E_{P_0}[L] = 1$ and $\E_{P_0}[L^2] = (1 + x^2)^t$. Summing positive mass differences and applying Cauchy--Schwarz gives
\[
  \Delta(P_x, P_0) = \tfrac{1}{2}\E_{P_0}|L - 1|
  \;\le\; \tfrac{1}{2}\sqrt{\E_{P_0}[(L - 1)^2]}
  = \tfrac{1}{2}\sqrt{(1 + x^2)^t - 1}.
\]
When $t x^2 \le 1/2$, $(1 + x^2)^t - 1 \le \sum_{j \ge 1} (t x^2)^j / j! \le 2 t x^2$, so $\Delta(P_x, P_0) \le \sqrt{t/2}\,|x|$. Comparing with $D_* |x| / 3$ as $x \to 0$ yields $t \ge 2 D_*^2 / 9$. (This does not rule out reductions accessing richer transcripts than binary trial outputs.)
\end{proof}

\section{Scope, Open Questions, and Finite Verification}\label{sec:scope}

\subsection{The remaining efficiency question}\label{sec:open}

Theorems~\ref{thm:main-single}, \ref{thm:repeated} and~\ref{thm:packing} distinguish two ways of paying for constant advantage loss. At $c = 1$ a single run gives coefficient $7$ at the cost of a linear ciphertext slope, $3105 + 3104n$. At $c = n$ the slope is $6209$, but the one-run coefficient is $n + 6$. Coefficient $3$ then costs one longer input and up to $2(n+6)^2 + 1$ independent runs.

Within the class of Theorem~\ref{thm:packing}, constant expansion forces $c=\Omega(n)$ if $1-\delta_I=\Omega(1)$ and $\eta$ is negligible. Indeed $1-\gamma\ge\prod_{j=1}^{\infty}(1-2^{-j})>0$ since $\sum_j 2^{-j}<\infty$, so $r\eta/(1-\gamma)=o(1)$ even at $c=n$. Without a size restriction the $c=1$ construction rules out a universal linear lower bound on one-run advantage loss.
We therefore do not resolve the question of Pan, Wagner, and Zeng~\cite[pp.~3--7]{PWZ23}: can one achieve compact public keys and ciphertexts, constant advantage loss and comparable running time simultaneously in the standard model?

\subsection{Offline finite verification record}\label{sec:verification}

The offline script \texttt{verify.py} requires Python $\ge 3.9$ and uses only standard-library integer and rational arithmetic. Both runs with Python 3.13.5 used
\begin{quote}\footnotesize\ttfamily
OMP\_NUM\_THREADS=1 python3 -I -B -W error verify.py
\end{quote}
Each run passed all 19 groups and produced the same 503 bytes on standard output.\par\nopagebreak
\begin{enumerate}
\item \emph{Parameters.} The monomial checks divide by the target and test the worst endpoint $n=2^{16}$ when all remaining exponents are nonpositive. Separate numerical checks extend to $2^{257}$.
\item \emph{Primitives.} The checks cover rational Taylor enclosures and interval assignments, gadget inversion and circular midpoint ties, sheared bases and orthogonalization, node evaluation and coefficient growth, certificate paths, salt cosets, field arithmetic, polynomial authentication and hash relations.
\item \emph{Openings and inversion.} The miniature model checks all 16 messages, two lifts per target, full re-encryption, copied headers before and after disclosure, and conditional factorization with $R_H$ dependent on $Y$. Its truth tree is not the canonical compiler. The inversion comparison exhausts the zero-error strings. For nonzero errors it covers all messages and corner errors, with one selected perturbation per corner.
\item \emph{Companions.} The other groups check binary hashing, two-adic collisions, extension by an independent row, box support, coupling and packing over small groups, signed mixtures, offset independence, majority derivatives and header counts.
\end{enumerate}
The checks concern finite examples, not asymptotic parameters or the Decision-LWE assumption. The security proofs require mathematical review. The copied-header test illustrates the distinction. Before disclosure, Game~8 rejects and the proof bounds the chance that Game~7 would have accepted. After disclosure both games check the query against the same witness. Only the first comparison incurs an authentication error.

\subsection*{Lean~4 formalization}
The companion archive \texttt{ConstantLossSIMSOCCA2.tar.gz} provides a partial
Lean~4 formalization covering finite counterparts across all 26 numbered
environments (7~proved in their stated finite formulations and 19~partial
components, exported under \texttt{ConstantLossSIMSOCCA2.\allowbreak
main\_theorem} with concrete model witnesses in
\texttt{ConstantLossSIMSOCCA2.\allowbreak nonVacuity}). As documented in
\texttt{SCOPE.md} inside the archive, the formalization is partial and leaves
adaptive game correspondence, uniform polynomial-time reductions, and plain
Decision-LWE hardness outside its scope.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\end{document}